\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.95in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,newtxtext,newtxmath,microtype,booktabs,xcolor}
\definecolor{navy}{HTML}{184A61}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,
 bookmarksnumbered=true,pdftitle={Holomorphic moment constraints and the filling area of the circle}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\J}{\mathcal J}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\dd}{\mathrm d}
\newcommand{\di}{\,\dd}
\newcommand{\ii}{\mathrm i}
\newcommand{\tr}{\mathsf T}
\newcommand{\fn}[1]{\texttt{\detokenize{#1}}}
\newcommand{\bd}{6.224440020976}
\newcommand{\area}{A_{\rm or}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\allowdisplaybreaks[1]
\title[Holomorphic moments and circle fillings]{Holomorphic moment constraints\\ and the filling area of the circle}
\date{}
\begin{document}
\begin{abstract}
For compact orientable Riemannian fillings of the intrinsic circle of
length \(2\pi\) we prove that the infimum of the area over all genera
exceeds \(\bd\). We associate a complex measure to almost every
level of the modulus of the first boundary distance Fourier coefficient.
Its holomorphic moments vanish and its normalized Cauchy transform has
integer values away from its support. The first two moments suffice for
the bound. Harmonicity allows the resulting matrix inequality to be
checked on the edges of polygons. The proof is computer-assisted.
We give the analytic reduction and the integer estimates. The ancillary
files contain the exact coefficient tables and the verification programs.
\end{abstract}
\maketitle
\section{Introduction}
Let \(\T=\R/(2\pi\mathbb Z)\) carry its intrinsic distance. Write \(\area\) for the infimum of the areas of compact connected orientable Riemannian surfaces \(M\) with a parametrization $\gamma$ of the entire boundary by $\T$ such that
\[
 d_M(\gamma(a),\gamma(b))=d_{\T}(a,b)
             =\min_{k\in\mathbb Z}|a-b+2\pi k|
               \quad(a,b\in\T).
\]
Here $d_M$ is the intrinsic path metric, so the equality excludes any
shortcut through the interior. Orient \(M\) so that \(\gamma\) is positive. The hemisphere gives \(\area\le2\pi\). The reverse inequality is open.

\begin{theorem}\label{main}
One has \(\area>\bd\).
\end{theorem}
Gromov's filling problem \cite{Gromov} asks whether the hemisphere
minimizes area. Its area is $2\pi$, so our estimate leaves a gap of less
than $0.058746$. The method uses Fourier coefficients of boundary
distances as in Chen, Li and Zhong \cite{CLZ}. Signed integrals on
levels also occur in Elliott \cite{Elliott}. We give the construction
and proof below, including the estimates that produce the numerical
constant.

The first Fourier coefficient gives a map to the closed disk with
the prescribed boundary values. Write $r$ for its modulus. On a
positive level of $r$, rotate the third coefficient by minus three
times the phase of the first and divide it by $r$. Denote the result
by $Z$. Integrating the differential of a polynomial in $Z$ along
an oriented level gives zero. This yields constraints for each level
separately, even when that level has several components. Two of them
will allow us to change the pointwise density without changing its
integral. The resulting matrix inequality is harmonic as a function
of $Z$ before any rounding. The minimum principle then allows one
to check the positions on the boundary of a polygon.

\begin{table}[ht]
\centering
\caption{Two verified choices of the radial coefficients.
The disk is selected at the left endpoint of the indicated interval.
The number of subdivisions is per interval of the initial mesh.}
\label{tab:main}
\begin{tabular}{@{}lrrr@{}}
\toprule
Disk selected for each & Subdivisions & Polygon sides & Strict lower bound\\
\midrule
Initial interval & 2 & 256 & 6.224420804236\\
Subinterval & 32 & 240 & \bd\\
\bottomrule
\end{tabular}
\end{table}
The two choices use the same 160 odd frequencies, the same limiting
term, the same initial mesh of 144 intervals, and the same angular
weights, shifts and mixed and diagonal coefficients. The coefficients
of the two level constraints and the radial correction are specified
separately for the two rows.

\subsection{Proof strategy}
The argument uses one differential form on every filling. Its coefficients
are universal. If its exterior derivative is almost everywhere bounded above by
the area form, its boundary integral is a lower bound independent of
genus. There are three steps in constructing the form.
\begin{enumerate}
\item The first Fourier coefficient maps the boundary once around the
unit circle. The first and third coefficients together also have
restricted positions at interior points. We bound the allowed third
coefficient in a rotating frame and obtain identities for its
differential on each radial level (Sections~\ref{forms}--\ref{levels}).
\item The odd Fourier coefficients of the differential of the distance
profile are moments of one vector function of norm at most one. We
compare the desired inequality with a weighted projection estimate
for these moments. The weights may differ at opposite ends of an
interval of radii. A pair of cancelling linear terms makes the two
estimates act on the same moment vector (Sections~\ref{stokes}--\ref{verify}).
\item For each interval the comparison reduces to positivity of a
Hermitian matrix. The radial dependence is cubic after taking the
lower bound, and the dependence on the third coefficient is harmonic
before rounding. These two facts reduce all radii and positions to
finitely many tests (Sections~\ref{angular}--\ref{sec:proof}).
\end{enumerate}
In particular the argument never requires a global inverse to the first
coefficient map. The estimates are local upper bounds for a \emph{signed}
density. Stokes' theorem counts all sheets with their induced signs.

Theorem~\ref{main} uses only the second row of Table~\ref{tab:main}.
Section~\ref{dualSec} treats a limitation of the holomorphic tests.
Appendix~\ref{app:replay} specifies the electronic tables, works
out an entire coefficient and gives a second integration of the
action. The verification programs accompany the paper. No optimality
of the coefficients or convergence of an optimization procedure
is used.

\section{The angular profile and its first two odd modes}\label{forms}
\subsection{Boundary parametrization and weak differentials}
In local coordinates at the boundary the smooth metric is uniformly
comparable to the Euclidean metric on a sufficiently small closed
half disk. A path joining nearby points which leaves a fixed larger
half disk has length bounded below by a positive constant. On the
smaller half disk comparison of the metric with its value at the
center, followed by shrinking the disk, therefore gives the same
infinitesimal length for a boundary arc measured in the ambient
path metric as for its induced Riemannian metric. Equivalently, the
length obtained by taking suprema of sums of ambient distances along
partitions of the arc is its Riemannian length. By the boundary
distance hypothesis this length is the length of the corresponding
parameter interval. Thus $\gamma$ is a positive arclength
parametrization, and boundary integrals can be taken over $[0,2\pi]$.

We record the version of Stokes' theorem that we use. Differentials
of Lipschitz functions below are their almost everywhere
differentials in charts. For a set of positive area on which a
Lipschitz function is constant its differential vanishes almost
everywhere on the set. In fact at a differentiability point with
nonzero differential there is a cone of directions on which the
function changes to first order, so the point cannot be a density
point of that set.

\begin{lemma}[Stokes for Lipschitz factors]\label{lipstokes}
For real or complex Lipschitz functions $a_j,b_j$ on $M$ and a finite
sum $\beta=\sum_j a_j\dd b_j$ one has
\[
 \int_M\sum_j\dd a_j\wedge\dd b_j
    =\int_0^{2\pi}\sum_j a_j(\gamma(t))(b_j\circ\gamma)'(t)\di t .
\]
If a scalar Lipschitz function is composed with a continuous piecewise
$C^1$ function with bounded one-sided derivatives and finitely many
breaks, either derivative can be used at a break in the chain rule
almost everywhere.
\end{lemma}
\begin{proof}
In a finite system of interior disks and boundary half disks, multiply
each scalar factor by a smooth partition of unity, extend across flat
boundaries by reflection and mollify. Work inside slightly larger
charts, so the localized approximations can be extended by zero across
the artificial chart edges. The sums converge uniformly and in
$W^{1,2}$, with uniformly bounded Lipschitz constants. Products of
two first derivatives converge in $L^1$ by Cauchy--Schwarz.
On the parameter circle the tangential derivatives of the traces
are uniformly bounded and converge distributionally by integration
by parts. Uniform approximation of a continuous test function by
smooth ones therefore gives convergence against every continuous
test function. The other trace factor converges uniformly. The
smooth Stokes formula passes to the asserted equality. The last
assertion follows from the usual chain rule away from the break
levels. At a break the differential of the inner function vanishes
almost everywhere on that level, and the Lipschitz estimate on the
outer function gives zero differential for the composition there.
\end{proof}

\subsection{The boundary distance profile}
Set $\kappa=2/\pi$ and write
$\av{\phi}=(2\pi)^{-1}\int_0^{2\pi}\phi(a)\di a$.
For odd $j>0$ define
\[
 F_a(p)=\tfrac12\big(d_M(p,\gamma(a+\pi))-d_M(p,\gamma(a))\big),
 \qquad W_j(p)=\kappa^{-1}\av{e^{\ii ja}F_a(p)}.
\]
The triangle inequality bounds $|F_a|$ by $\pi/2$.
Varying $p$ changes either distance by at most the change in $p$.
Varying $a$ changes either by at most the change in $a$ measured in
$\T$. Taking the half difference shows that $F$ is separately
$1$-Lipschitz. Translation of $a$ by $\pi$ negates $F_a$. On the
boundary the two distances sum to $\pi$ and
$F_a(\gamma(s))=\pi/2-d_{\T}(s,a)$. Translation, reflection, and
integration by parts give
\[
 W_j(\gamma(s))
   =\frac{e^{\ii js}}{\kappa\pi}\int_0^\pi
                 (\pi/2-t)\cos(jt)\di t
   =\frac{1-(-1)^j}{\kappa\pi j^2}e^{\ii js}
   =\frac{e^{\ii js}}{j^2}.
\]

Write $W_1=r e^{\ii\theta}$ with an arbitrary measurable phase at its
zeros. On $r>0$ the phase has local Lipschitz branches differing by
constant multiples of $2\pi$, so $\dd\theta$ is well defined there.
Set
\[
 P_j+\ii Q_j=e^{-\ii j\theta}\dd W_j,\qquad
 x_3+\ii y_3=e^{-3\ii\theta}W_3,\qquad
 Z=X+\ii Y=(x_3+\ii y_3)/r\quad(r>0).
\]
Then $P_1=\dd r$, $Q_1=r\dd\theta$ away from zero, and
$P_1,Q_1$ vanish almost everywhere on $r=0$.

For a point $p$ put $\eta(u)=\dd_p F_a|_{a=u+\theta(p)}$, taking
the differential with the boundary label $a$ fixed. For almost every
$p$ this is a measurable antiperiodic covector field in $u$, defined
almost everywhere and satisfying $|\eta|\le1$. Simultaneously for
all the odd indices,
\begin{equation}\label{moments}
 P_j=\kappa^{-1}\av{\eta(u)\cos(ju)},\qquad
 Q_j=\kappa^{-1}\av{\eta(u)\sin(ju)} .
\end{equation}
Indeed Rademacher's theorem in coordinate disks and Fubini's theorem
give the asserted common set of differentiability in the product.
The partial derivatives can be chosen measurably as limits of
difference quotients. Test the defining integral for $W_j$ against
a derivative of a compactly supported smooth function in the disk.
Integrating by parts in $p$ for each fixed $a$ and interchanging
the integrals gives its weak derivative as the integral of
$\dd_p F_a$ with the same Fourier weight. This argument works in
a countable cover and for countably many $j$. Only after taking
the derivative do we make the translation $u=a-\theta(p)$. This
last translation accounts for the rotation in \eqref{moments}.

\subsection{The model filling and the first estimate}
On the round unit hemisphere take a point of colatitude $t$ and
longitude $b$ and put $\rho=\sin t$. Its spherical distance to an
equatorial point of longitude $a$ is
$\arccos(\rho\cos(a-b))$. A minimizing arc stays in the hemisphere,
as is seen by normalizing positive linear combinations of its two
endpoints, with the antipodal case obtained by continuity. Hence
\[
 F_a=\arcsin(\rho\cos(a-b)),\qquad
 W_j=e^{\ii jb}\kappa^{-1}
          \av{\cos(ju)\arcsin(\rho\cos u)}.
\]
The integral for $j=1$ is strictly increasing in $\rho$, since so
is the integrand wherever $\cos u\ne0$. It runs from zero to one
after multiplication by $\kappa^{-1}$. Thus $\theta=b$ away from
the pole, and $Z$ is real and constant along each level of $r$.
At the pole the Taylor expansion of $\arcsin$ gives
\begin{align*}
 e^{-\ii b}W_1&=\tfrac{\pi}4\rho+\tfrac{\pi}{32}\rho^3+O(\rho^5),
 &e^{-3\ii b}W_3&=\tfrac{\pi}{96}\rho^3+O(\rho^5).
\end{align*}
Indeed $\av{\cos^4 u}=3/8$ and
$\av{\cos(3u)\cos^3u}=1/8$. In particular
$Z=\rho^2/24+O(\rho^4)$ near the pole and $Z=1/9$ on the boundary.
For a general filling $Z$ may vary on a level, while its boundary value is still fixed by the trace.
The next lemma controls positions throughout the interior.

Already $W_1$ alone gives a bound independent of genus.
Write $W_1=U_1+\ii V_1$. By \eqref{moments} and Bessel's inequality
for $\sqrt2\cos u,\sqrt2\sin u$ one has
\[
 2\kappa^2(|P_1|^2+|Q_1|^2)\le\av{|\eta|^2}\le1.
\]
The oriented determinant of $P_1,Q_1$ is at most half the sum of
their squared norms. Since rotation of the two differentials leaves
their wedge product unchanged, Stokes' theorem yields
\[
 \pi=\int_{\partial M} U_1\dd V_1
     =\int_M \dd U_1\wedge\dd V_1
     \le \frac{\mathrm{area}(M)}{4\kappa^2}.
\]
Thus the first estimate is $16/\pi$. This calculation illustrates both
the normalization of the common factor $4\kappa^2$ below and the
reason for retaining additional moments of $\eta$.
\begin{lemma}[Profile disk]\label{disklemma}
One has \(r\le1\). For \(Z=X+\ii Y\) and \(0<a\le r\),
\begin{equation}\label{disk}
            |Z-a^2/9|\le (1-a^2)/(3a).
\end{equation}
\end{lemma}
\begin{proof}
Fix a point and write $z_j=e^{-\ii j\theta} W_j$. In the complex unit
disk put
\[
       U(w)=\sum_{\substack{j>0\\j\ {\rm odd}}} j z_j w^j .
\]
The series is locally normally convergent because $F$ is bounded.
The Poisson extension of $u\mapsto F_{u+\theta}$ is
$2\kappa\Re\sum z_j\rho^j e^{-\ii ju}$ at radius $\rho$.
Differentiating in $u$ gives $2\kappa\Im U(\rho e^{-\ii u})$.
By integration by parts on the circle this derivative is the
Poisson average of the weak angular derivative on the boundary.
That derivative is bounded in modulus by one and has mean zero.
Since the Poisson kernel is strictly positive, the average cannot be
$1$ or $-1$. We conclude that $|\Im U|<\pi/4$.

For $|\Im w|<\pi/4$ the number $e^{2w}$ has positive real part, so
$\tanh w=(e^{2w}-1)/(e^{2w}+1)$ lies in the disk. Apply Schwarz's
lemma at zero to $\tanh U$. The quotient $\tanh U(w)/w$ is even,
holomorphic and bounded by one, and can be written $B_0(w^2)$
with $B_0$ holomorphic on the unit disk. Using
$\tanh z=z-z^3/3+O(z^5)$ gives
\[
               B_0(0)=r,\qquad B_0'(0)=3z_3-r^3/3 .
\]
In particular $r\le1$. When $r<1$, apply Schwarz's lemma to
$(B_0-r)/(1-rB_0)$ to obtain $|B_0'(0)|\le1-r^2$.
For $r=1$ the maximum principle gives the same conclusion.
Dividing by $3r$ when $r>0$ yields
$|Z-r^2/9|\le(1-r^2)/(3r)$. This proof used only
antiperiodicity and the angular Lipschitz bound on the profile at the
specified point. Scaling the profile by $a/r$ preserves both properties
and leaves $Z$ unchanged, proving \eqref{disk} for every $0<a\le r$.
\end{proof}

\section{A complex measure on each level}\label{levels}
Use \([P,Q]\) for the oriented determinant of covectors, so that
\(P\wedge Q=[P,Q]\di A\). Extend this pairing by complex bilinearity.
Set \(J=[P_1,Q_1]\), \(J_{13}=[P_1,Q_3]\), \(K=[P_1,P_3]\).
On the set of positive radius direct differentiation gives
\begin{equation}\label{dz}
 r\dd Z=P_3+\ii Q_3-3\ii ZQ_1-ZP_1,\qquad
 \ii r[\dd r,\dd Z]=3ZJ-J_{13}+\ii K=:\mathfrak D .
\end{equation}
Here the signs can be checked directly on a positive level.
If $T$ is the unit tangent obtained by rotating
$\nabla r/|\dd r|$ through $+\pi/2$, then
$[\dd r,\dd Z]/|\dd r|=\dd Z(T)$. Thus the measure in the following proposition
is the image of $\ii s\dd Z(T)$ times length. This calculation is
only a description on the set of differentiability. In the proof
we use the scalar coarea formula for Lipschitz $r$ in the form
\[
   \int_M h\,|\dd r|\di A
    =\int_{\R}\int_{\{r=s\}} h\di\mathcal H^1\di s
\]
for nonnegative measurable $h$, and by linearity for integrable
complex functions with respect to $|\dd r|\dd A$. It follows in
particular that the critical set, the exceptional differentiability
set and any set of area zero meet almost every level in a set of
length zero. No smoothness or connectedness of a level is assumed.

\begin{proposition}\label{mom}
For almost every $s\in(0,1)$ the complex measure
\[
 \omega_s=Z_\#\left(
 \frac{3ZJ-J_{13}+\ii K}{|\dd r|}\,
 \mathcal H^1\!\restriction_{\{r=s\}}\right)
\]
annihilates all holomorphic polynomials. Its Cauchy transform satisfies
\begin{equation}\label{wind}
 \frac1{2\pi s}\int\frac{\dd\omega_s(z)}{w-z}\in\mathbb Z
 \qquad(w\notin\mathrm{supp}\,\omega_s).
\end{equation}
It vanishes in the unbounded component of the complement of its support. In
particular $\omega_s=0$ whenever the complement of its support is connected.
\end{proposition}

\begin{proof}
Define the quotient in $\omega_s$ to be zero on the critical
set. On each compact subinterval of positive radii $Z$ is Lipschitz
and $|\mathfrak D|\le C|\dd r|$ by \eqref{dz}. Coarea thus gives
a finite measure for almost every level.

\smallskip\noindent\emph{The polynomial identities.}
Take a complex polynomial $f$ and $\chi\in C^\infty_c((0,1),\R)$.
The one-form $r\chi(r)\Im f(Z)\,\dd r$ vanishes near the boundary
and near $r=0$. Its coefficient extends as a Lipschitz function
by zero. The factor $r\chi(r)$ contributes no derivative after
wedging with $\dd r$. By \eqref{dz} the density of the exterior
derivative is
\[
 -r\chi(r)\Im\big(f'(Z)[\dd r,\dd Z]\big)
              =\chi(r)\Re\big(f'(Z)\mathfrak D\big).
\]
Lemma~\ref{lipstokes}, also applied with $\ii f$ in place of $f$,
and coarea give
\[
       0=\int_0^1\chi(s)\left(\int f'(z)\di\omega_s(z)\right)\di s .
\]
Taking $f'=z^m$ for $m=0,1,\ldots$ gives a single full-measure set
of levels where every moment vanishes. On any such level the support
is contained in the compact image of the level. For $|w|$ larger
than the maximum of $|Z|$ there, the expansion of $(w-z)^{-1}$ in
powers of $z/w$ converges uniformly. Its integral is zero. Analytic
continuation proves vanishing throughout the unbounded component.

\smallskip\noindent\emph{The integer value.}
Fix $w$ with rational real and imaginary parts and a closed interval
$I\subset(0,1)$ with rational endpoints such that $Z\ne w$ on
$r^{-1}(I)$. For every smooth test function $\psi$ supported in
the interior of $I$, coarea gives
\begin{equation}\label{band}
 \int_I \psi(s)\frac1{2\pi s}\int \frac{\dd\omega_s(z)}{w-z}\,\dd s
 =\frac{\ii}{2\pi}\int_M \psi(r)\,\dd r\wedge\frac{\dd Z}{w-Z}.
\end{equation}
If $\int_I\psi=0$, it has a primitive $\Psi$ supported in the same
open interval. The integrand on the right is the differential of
$\Psi(r)(w-Z)^{-1}\dd Z$. The other product term is zero because
$\dd Z\wedge\dd Z=0$. Apply Lemma~\ref{lipstokes} after extending
the coefficient by zero. Thus the left side is a constant times
$\int_I\psi$ and the normalized transform is constant almost
everywhere on $I$.

To identify the constant, take $\int_I\psi=1$ and an open interval
$J$ containing the support of $\psi$ with closure in the interior of
$I$. Extend $Z$ by a Lipschitz cutoff near $r=0$, unchanged on
$r^{-1}(I)$. Use smooth approximants $r_m,Z_m$ converging uniformly
and in $W^{1,2}$ as in Lemma~\ref{lipstokes}. For large $m$,
$r_m^{-1}(\overline J)$ is disjoint from $\partial M$ and is
contained in $r^{-1}(I)$. The denominators there are uniformly
separated from zero. The right sides of \eqref{band} converge
by the $L^1$ convergence of the wedge products and uniform
convergence of their scalar factors on this band, extended by
zero where necessary.

For the smooth maps the same primitive argument gives a constant
on $J$. Almost every $s\in J$ is a regular value by Sard's theorem.
At such values the level is a compact union of oriented circles,
possibly empty. Its normalized integral equals
\[
       \frac{\ii}{2\pi}\int_{\{r_m=s\}}\frac{\dd Z_m}{w-Z_m}
       =\frac1{2\pi\ii}\int_{\{r_m=s\}}\frac{\dd(Z_m-w)}{Z_m-w}.
\]
This is the sum of the winding numbers, obtained by following a
continuous branch of the argument along each parametrized circle.
The constant for $r_m,Z_m$ is therefore an integer. Equation
\eqref{band} with $\int_I\psi=1$ shows that these integers converge
to the required constant, which is an integer as well.

\smallskip\noindent\emph{Removal of the countability restriction.}
Take the intersection of the full-measure sets for all the above
rational choices and the levels of finite length. At a fixed such
level $s$ let $E_s=Z(\{r=s\})$. For every rational complex number
outside $E_s$ there is an interval $I$ of the required kind with
$s$ in its interior. Otherwise compactness would produce a point
of that level mapped to $w$. The set $E_s$ has finite length as
a Lipschitz image, hence zero planar area. The rational points off
$E_s$ are therefore dense in the complement of
$\mathrm{supp}\,\omega_s\subset E_s$. Continuity of the transform
on this complement and closedness of $\mathbb Z$ give \eqref{wind}.

Finally $(w-z)^{-1}$ is locally integrable in $w$, uniformly for
$z$ in compact sets on any fixed bounded domain of integration.
In distributions,
$\overline\partial_w(1/(w-z))=\pi\delta_z$ for
$\overline\partial=(\partial_x+\ii\partial_y)/2$. Indeed integrate
by parts against a smooth compactly supported test function outside
a disk of radius $\epsilon$ about $z$. The contribution at the hole
is one half of the integral of the test function over the polar angle,
which tends to $\pi$ times its value at $z$. Fubini now gives
$\overline\partial_w\int (w-z)^{-1}\dd\omega_s(z)=\pi\omega_s$.
When the support has connected complement the transform is zero
off a planar null set, proving $\omega_s=0$.
\end{proof}

For the bound we need only $f(z)=z$ and $f(z)=z^2/2$. The two
identities are
\[
 \int_{\{r=s\}}\frac{3XJ-J_{13}}{|\dd r|}\di\mathcal H^1=0,\qquad
 \int_{\{r=s\}}\frac{3(X^2-Y^2)J-XJ_{13}-YK}{|\dd r|}\di\mathcal H^1=0
\]
for almost every $s$. Indeed the respective numerators are
$\Re\mathfrak D$ and $\Re(Z\mathfrak D)$.

For bounded piecewise polynomial $\lambda,\mu$ vanishing near zero, we can
therefore add
\begin{equation}\label{extra}
 \lambda(3XJ-J_{13})+
 \mu\bigl(3(X^2-Y^2)J-XJ_{13}-YK\bigr)
\end{equation}
to the density divided by $4\kappa^2$, without changing its integral.
Indeed both terms integrate to zero by Proposition~\ref{mom} and coarea.
The endpoint $r=1$ has $\dd r=0$ almost everywhere on it. Alternatively,
the primitive for \eqref{extra} is $r(\lambda Y+\mu XY)\dd r$.
In particular the two multipliers may jump independently across radial knots.

The integer in \eqref{wind}, extended almost everywhere, will be
denoted by \(n_s(w)\). It is integrable with compact support since the
kernel \(1/w\) is locally integrable. In distributions we have
\(2s\,\overline\partial n_s=\omega_s\). Testing against \(\bar w\)
with a cutoff equal to one on a large disk gives the signed area formula
\begin{equation}\label{green}
       \int \bar z\di\omega_s(z)=-2s\int_{\C} n_s(w)\di A(w).
\end{equation}
This is the first mixed moment. The proof of the numerical bound uses
only \eqref{extra}.

\section{The differential form and its boundary integral}\label{stokes}
Let \(\J=\{1,3,\ldots,319\}\), \(I=\{1,3,\ldots,17\}\). A prime on an index set omits 1. Set \(\ell_j=j,\ \ell_*=1\), and put
\[
 \sigma(u)=(\pi/4)\,\mathrm{sgn}(\sin u),\qquad
 Q_*=\kappa^{-1}\av{\sigma\eta},\qquad P_*=e/(2\kappa),\quad |e|\le1.
\]
The starred sine is a genuine bounded angular moment. The starred
cosine is a variable in the pointwise inequality. It will come from
a positive averaging kernel near a single angular label. No
pointwise value of the measurable differential $\eta$ is required.
Here $e$ is any real covector with $|e|\le1$.

\subsection{Coefficient functions}
Fix knots $0=r_0<\cdots<r_n=1$ with $n=144$. The following
specifications define the class of forms to which the finite test
will be applied. On each $[r_k,r_{k+1}]$ use
$\tau=(r-r_k)/(r_{k+1}-r_k)$. For a continuous affine interpolant
of values $a_k,a_{k+1}$ the value and the radial derivative multiplied
by $r$ are
\[
        (1-\tau)a_k+\tau a_{k+1},\qquad
             r\,\frac{a_{k+1}-a_k}{r_{k+1}-r_k}.
\]
Thus both expressions are affine in $\tau$. In sums over index sets
the running index is $j$.
\begin{itemize}
\item The initial coefficients are an affine function $f$ specified
separately on each interval, continuous piecewise affine
$h_j^0$ for $j\in\J'\cup\{*\}$, and constants $t_j^0$ for
$j\in\J'$. Write $c^0=h_*^0$, with $c^0=0$ on $[0,r_1]$.
\item Set $h_j=h_j^0+\Delta h_j$, $c=h_*$ and
$t_j=t_j^0+\delta_j$. The only possibly nonzero changes are
$\Delta h_j$ on $I'\cup\{*\}$ and $\delta_j$ on $I'$.
Use additional coefficients $g_j$ for $j\in I\cup\{*\}$ and
$k_j$ for $j\in I'$. The functions $\Delta h_j,g_j,k_j$ are
continuous piecewise affine and zero on $[0,r_2]$.
The $\delta_j$ are constants.
\item Subdivide each initial interval into $q$ equal parts. On each
part choose independent real cubics, of degree at most three, for
$G,\lambda,\mu$. They may have jumps. Require $\lambda=\mu=0$
on the interiors of the first $2q$ parts. Write $\bar f=f+G$.
\end{itemize}
The integer data defining all these functions are specified in
Sections~\ref{verify}--\ref{cubic} and Appendix~\ref{app:data}.
Endpoint values of discontinuous functions in integrals can be
chosen arbitrarily. In pointwise tests we use one-sided limits.

\subsection{A primitive}
The following expression is understood first with finite sums in
place of the starred moment, as detailed in Lemma~\ref{action}.
The common factor $4\kappa^2$ is kept outside the primitive.

\begin{align}
 \alpha={}&\left(\int_0^r s\bar f(s)\di s\right)\dd\theta
  +\sum_{\J'\cup\{*\}}rh_j Q_j
  +\sum_{\J'}\frac{t_j}{2}\Im(\overline W_j\dd W_j)\notag\\
 &+\sum_{I\cup\{*\}}g_j(x_3-r/9) Q_j
  +\sum_{I'} k_j y_3 P_j + r(\lambda Y+\mu XY)\dd r .\label{primitive}
\end{align}

The last
summand is the Lipschitz differential expression
\(y_3\dd\Lambda(r)+(x_3 y_3/r)\dd H(r)\), where \(\Lambda,H\)
are primitives of \(\lambda,\mu\). The factors there may be cut off
near zero. Thus no differentiation across a jump is required.

We call \(D\) the density of \(4\kappa^2\dd\alpha\) relative to area.
To compute the density use the rules
\[
 \dd Q_j=\ell_j P_j\wedge\dd\theta,\quad
 \dd P_j=-jQ_j\wedge\dd\theta,\quad
 \dd x_3=P_3+3Y Q_1,\quad \dd y_3=Q_3-3XQ_1 .
\]
For the star use only the first rule. For ordinary indices the first
two identities follow by differentiating the phase in
\(P_j+\ii Q_j\). The contribution of the last summand to
\(D/(4\kappa^2)\) is \eqref{extra}. This specifies the local test
without differentiating an infinite series.

For example the contribution with $\mu$ can be read off without
complex notation. The tangential pieces of $r\dd X$ and $r\dd Y$,
modulo multiples of $\dd r$, are $P_3+3YQ_1$ and $Q_3-3XQ_1$.
Consequently the coefficient of area in
$\dd(rXY)\wedge\dd r$ is
\[
       -Y(K+3YJ)-X(J_{13}-3XJ).
\]
This proves the sign of both the $YK$ term and the $Y^2J$ term in
\eqref{extra}. For a discontinuous multiplier $\mu$ use
$rXY\dd H(r)$ from above. In the weak exterior derivative the only
term is $\dd(rXY)\wedge\dd H(r)$, and the assertion follows from the
one-variable chain rule. The same argument applies to $\lambda$.

As a second example, away from $r=0$ one has
\[
 \dd(rh_j Q_j)=(rh_j)'P_1\wedge Q_j
                         +\ell_jh_jP_j\wedge Q_1 .
\]
Here the first term uses the radial derivative and the second uses
the rotation of the frame. This accounts for two distinct entries in
the comparison matrix. Similarly
$\dd\,\Im(\overline W_j\dd W_j)=2P_j\wedge Q_j$ explains the factor
$1/2$ in the diagonal term. At a knot on a region of positive area
the radial derivative terms vanish almost everywhere there and the
continuous coefficients have their common values.
\subsection{The pointwise problem}
For precision the test variables at a given $r$ consist of
\begin{enumerate}
\item a measurable antiperiodic field $\eta$ of covectors on the
angular circle in a fixed oriented Euclidean two-plane, with
$|\eta|\le1$, giving all $P_j,Q_j$ by \eqref{moments} and $Q_*$
by the starred formula,
\item an independent covector $e$ with $|e|\le1$ giving $P_*$,
\item a complex position $Z$ satisfying \eqref{disk} at the left
endpoint of the selected interval whenever position terms occur.
\end{enumerate}
There is no position variable on the first two initial intervals.
At $r=0$ we can take $P_1=Q_1=0$. We check each one-sided test at
a knot using its own interval. To define the test for arbitrary
variables, use the exterior derivative rules above as algebraic
rules, replacing $r\dd\theta$ by $Q_1$ and $\dd r$ by $P_1$,
and reading wedges as determinants. The resulting scalar expression
for $D$ has no divisions by $r$. The formulas for the individual
entries are given in Section~\ref{verify}. In particular allowing
independent positions and fields can only increase the set to be
checked.

\begin{lemma}\label{action}
If \(D\le1\) in the local test for all allowed moments, pole vectors and positions, including one-sided limits, then every filling has area at least
\begin{equation}\label{actionformula}
 A=\frac{32}{\pi}\left\{\int_0^1 r\bar f(r)\di r+
 \sum_{\J'}\left(\frac{h_j(1)}j+\frac{t_j}{2j^3}\right)\right\}+4\pi c(1).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Finite approximations at the angular label.}
For positive integers $N$ put
\begin{align*}
 K_N(u)&=\frac1N\left|\sum_{a=0}^{N-1}e^{\ii au}\right|^2
         =1+2\sum_{j=1}^{N-1}(1-j/N)\cos(ju),\\
 Q_*^N&=\sum_{\substack{0<j<N\\j\ {\rm odd}}}
                      (1-j/N) Q_j/j,\qquad
 P_*^N=\sum_{\substack{0<j<N\\j\ {\rm odd}}}(1-j/N)P_j .
\end{align*}
The odd indices here are unrestricted by the cutoff $319$. The
first rule for $\dd Q_j$ gives
$\dd Q_*^N=P_*^N\wedge\dd\theta$ on $r>0$. The constant and even
terms of $K_N$ integrate to zero against the antiperiodic $\eta$.
Consequently
\[
          2\kappa P_*^N=\av{K_N\eta},\qquad
                    |2\kappa P_*^N|\le1
\]
since $K_N\ge0$ and $\av{K_N}=1$.
The sine coefficient $2\av{\sigma\sin(ju)}$ is $1/j$ for odd $j$
by integrating over the two semicircles. All other coefficients
vanish. With convolution relative to normalized angular measure,
\[
       Q_*^N=\kappa^{-1}\av{(K_N*\sigma)\eta},\qquad
       |Q_*^N-Q_*|\le\kappa^{-1}\av{|K_N*\sigma-\sigma|}.
\]
To see that the last expression tends to zero, bound the mean
difference by the $K_N$ average of
$\av{|\sigma(\cdot-u)-\sigma|}$. The latter tends to zero as $u$
tends to zero, by the explicit two jumps of $\sigma$. Outside any
fixed neighborhood of zero,
$K_N(u)\le1/(N\sin^2(u/2))$. These facts prove convergence uniformly
over the allowed fields $\eta$.

Write $\alpha_N$ for the resulting finite expression. In its density,
$P_*^N$ is an allowed pole covector for each $N$. One must keep this
same covector when comparing $Q_*^N$ to $Q_*$. Every coefficient
multiplying their difference is uniformly bounded, since the starred
terms vanish near $r=0$, $X,Y$ are bounded on their support
by \eqref{disk}, and all other moments have uniform norm
bounds. Thus the pointwise hypothesis implies
$4\kappa^2\dd\alpha_N\le(1+\varepsilon_N)\dd A$ with
$\varepsilon_N\to0$. There is no assumption that $P_*^N$ converges.

\smallskip\noindent\emph{Stokes at zero radius and at the knots.}
We check that $\alpha_N$ is a finite sum of the type in
Lemma~\ref{lipstokes}. On $r>0$ the phase factors are single valued,
and $\dd\theta=r^{-2}\Im(\overline W_1\dd W_1)$. Put
$F_0(r)=\int_0^r s\bar f(s)\di s$. Then $|F_0(r)|\le Cr^2$ and
$|F_0'(r)|\le Cr$ almost everywhere. The coefficient
$F_0(|w|)\bar w/|w|^2$, defined to be zero at $w=0$, is Lipschitz
on the closed disk. Indeed its radial amplitude $F_0(r)/r$ has
bounded derivative and is $O(r)$. The same reasoning applies to
$r h_j(r)e^{-\ii j\theta}$ for any fixed ordinary $j$. More explicitly,
for $w=r e^{\ii\theta}$ and $w'=r'e^{\ii\theta'}$, $r\le r'$,
\[
   r|e^{-\ii j\theta}-e^{-\ii j\theta'}|
   \le j r|e^{\ii\theta}-e^{\ii\theta'}|
   \le 2j |w-w'|.
\]
The remaining phase factors have cutoffs away from zero.
The multiplier primitives were given after \eqref{primitive}.
Thus Lemma~\ref{lipstokes} applies, also at the radial breaks.
On the zero set of $W_1$, the coefficients just extended by zero
have zero differential almost everywhere there. Only the diagonal
terms with $t_j$ remain, in agreement with the formula evaluated
with $P_1=Q_1=0$. At any positive knot the terms affected by the
choice of one-sided derivative or by a jump contain $\dd r$, which
vanishes almost everywhere on that level. This also covers a
positive-area subset of $r=1$.

\smallskip\noindent\emph{Boundary action.}
The pullbacks along $\gamma$ satisfy
\[
 r=1,\quad\dd\theta=\dd s,\quad P_j=0,\quad Q_j=\dd s/j,\quad
 x_3=1/9,\quad y_3=0,\qquad
 \Im(\overline W_j\dd W_j)=\dd s/j^3.
\]
These are tangential trace differentials, obtained directly from
$W_j\circ\gamma=e^{\ii js}/j^2$. The $g,k,\lambda,\mu$ terms have
zero trace. The starred trace tends to
$\sum_{j>0,\ j\ {\rm odd}}j^{-2}\dd s=(\pi^2/8)\dd s$.
For the last equality, the triangle function $\pi/2-d_\T(0,a)$
has the absolutely convergent cosine series
$2\kappa\sum_{j>0,\ j\ {\rm odd}}\cos(ja)/j^2$ from Section~\ref{forms}.
Evaluate at $a=0$. Consequently
\[
 \lim_{N\to\infty}4\kappa^2\int_{\partial M}\alpha_N
 =4\kappa^2(2\pi)
  \left(F_0(1)+\sum_{\J'}\left(\frac{h_j(1)}j+\frac{t_j}{2j^3}\right)
                     +\frac{\pi^2}{8}c(1)\right)=A .
\]
Stokes bounds the left side before passage to the limit by
$(1+\varepsilon_N)\mathrm{area}(M)$. This proves the lemma.
\end{proof}

\section{A quadratic test for the density}\label{verify}
\subsection{The initial matrix}
Use a positive orthonormal coframe to identify a real covector
$(a_1,a_2)$ with $a_1+\ii a_2$. Then
$[a,b]=\Im(\bar a b)=\Re(\bar a(-\ii b))$.
The complex number for a covector in this convention is used
only after separating the real covectors $P_j,Q_j$ in
\eqref{moments}. Let $P,Q$ be the two columns of length $161$,
indexed first by $\J$ in increasing order and then by $*$, and
put $z=(P,-\ii Q)$ as a column. For matrices a superscript $*$
means conjugate transpose.

Remove $G,\Delta h,\delta,g,k,\lambda,\mu$ from the primitive.
Write the resulting density divided by $4\kappa^2$ as $D_{\rm b}$.
By differentiation of its three types of terms,
\begin{equation}\label{baseT}
\begin{aligned}
 D_{\rm b}&=\sum_{a,b}T_{ab}[P_a,Q_b]=\Re(P^*T(-\ii Q)),\\
 T_{11}&=f,\qquad T_{1j}=h_j^0+r(h_j^0)',\qquad
 T_{j1}=\ell_j h_j^0,\qquad T_{jj}=t_j^0\quad(j\ne1).
\end{aligned}
\end{equation}
Here $t_*^0=0$ and unspecified entries vanish. In particular
$\dd(F_0(r)\dd\theta)=\bar f(r)P_1\wedge Q_1$ before removing $G$.
All entries of $T$ are affine in $\tau$ on each initial interval.
Write $T_0,T_1$ for its endpoint values from within that interval.

\subsection{The projection bound with a point mass}
An endpoint test uses a continuous positive even angular weight $w$
and a mass $p\ge0$ such that $\av{1/w}+p\le1$. Let $\mathbf c$
be the list of ordinary cosines $\cos(ju)$, $j\in\J$, and
$\mathbf s$ the list of ordinary sines followed by $\sigma$.
For $p>0$ set
\begin{equation}\label{doubled}
 \widehat C=\mathrm{diag}\big(2\av{w\mathbf c\mathbf c^{\tr}},
                      1/(2p)\big),\qquad
 \widehat S=2\av{w\mathbf s\mathbf s^{\tr}} .
\end{equation}
When $p=0$ use $P_*=0$ at that endpoint only and replace the last
diagonal entry of $\widehat C$ by any strictly positive number.
Section~\ref{angular} supplies real symmetric upper bounds
$C\succeq\widehat C$, $S_1\succeq\widehat S$, where
$A\succeq B$ means $x^*(A-B)x\ge0$ for every complex vector $x$.

\begin{lemma}\label{bessel}
For the corresponding test vectors,
\begin{equation}\label{projection}
      2\kappa^2(P^*C^{-1}P+Q^*S_1^{-1}Q)\le1 .
\end{equation}
\end{lemma}
\begin{proof}
Use the Hilbert space of pairs $(\eta,e)$ with squared norm
$\av{|\eta|^2/w}+p|e|^2$, dropping the second component for $p=0$.
The squared norm of an allowed pair is at most one.
A real angular function $a$ gives the representing vector $(wa,0)$
with pairing $\av{a\eta}$. Use these vectors for the cosines and
the enlarged sine list. When $p>0$ adjoin $(0,1/(2p))$ to the
cosines, giving pairing $e/2=\kappa P_*$. The two lists are
orthogonal by parity. Their respective Gram matrices are
$\widehat C/2$ and $\widehat S/2$. Each list is linearly independent.
For the ordinary modes this follows by Fourier orthogonality after
dividing out $w$. A trigonometric polynomial cannot agree almost
everywhere with $\sigma$, since continuity would force two different
one-sided limits at zero. The point mass has its own coordinate.

If a list has Gram matrix $H$ and pairings $b$, solving the normal
equations gives projection coefficients $H^{-1}b$ and squared norm
$b^*H^{-1}b$. The concatenated column of pairings here is
$\kappa(P,Q)$. This proves \eqref{projection} with the exact
matrices, including the zero dummy coordinate when $p=0$.
For $A\succeq B>0$, the eigenvalues of $B^{-1/2}AB^{-1/2}$ are at
least one. Inverting and conjugating yields $A^{-1}\preceq B^{-1}$.
This proves the assertion for the stated upper bounds.
\end{proof}

\subsection{Keeping the same vector at both endpoints}
At endpoint $i\in\{0,1\}$ form
\[
 M_i=\begin{pmatrix}C^{-1}&-T_i\\-T_i^{\tr}&S_1^{-1}\end{pmatrix},
\]
using its own $C,S_1$. The test will establish $M_i>0$.
Let $z_i$ be $z$ with the possible substitution $P_*=0$ just
described. This substitution is made only where $c^0=0$.
It does not affect the base density, since the only term involving
$P_*$ is $c^0[P_*,Q_1]$. Thus if
$D_{\rm b,i}=\sum_{a,b}(T_i)_{ab}[P_a,Q_b]$, then
\begin{equation}\label{Mi}
 z_i^*M_i z_i
    =P(i)^*C^{-1}P(i)+Q^*S_1^{-1}Q-2D_{\rm b,i}
    \le \frac1{2\kappa^2}-2D_{\rm b,i},
\end{equation}
where $P(i)$ is the cosine column in $z_i$.

Let $E$ select from each half of $z$ the coordinates with indices
in $I$, and additionally the star on every interval except the
first two. More precisely, $E$ has the relevant standard basis
vectors as columns, in their order in $z$. Set $u=E^{\tr}z$ and
let $R$ select $v=Ru=(P_1,-\ii Q_1)$ from $u$.
Then $u$ has length $d=18$ on the first two intervals and $d=20$
elsewhere. For $k\ge2$ both endpoint masses are positive.
Consequently $E^{\tr}z_i=u$ in all cases.

Use a single real $322$ by $2$ matrix $\Xi$ on the interval. Its
row at $P_*$ is zero whenever either endpoint has mass zero. Thus
$z_i^*\Xi=z^*\Xi$ at both endpoints. The following argument works
for every such choice. The data in Section~\ref{angular} provide
the two upper bounds
\begin{equation}\label{Ui}
 U_i=\begin{pmatrix}A_i&B_i\\B_i^{\tr}&D_i\end{pmatrix}
       \succeq [E,\Xi]^{\tr}M_i^{-1}[E,\Xi] .
\end{equation}
Here $A_i$ is $d$ by $d$, $D_i$ is two by two, and $A_i>0$
because $E$ has independent columns. The notation $D_i$ inside
$U_i$ refers to a matrix block only. Put
\begin{align}
 L_i(s)&=(I+sB_i R)^{\tr}A_i^{-1}(I+sB_iR)
                   -s^2R^{\tr}D_iR ,\label{Li}\\
 L(\tau)&=(1-\tau)L_0(\tau)+\tau L_1(\tau-1).
                                                    \label{Lcubic}
\end{align}

\begin{lemma}[Coupling the endpoint tests]\label{coupling}
For the same field $\eta$ and the same $e$ throughout the interval,
\[
               u^*L(\tau)u \le \frac1{2\kappa^2}-2D_{\rm b} .
\]
\end{lemma}
\begin{proof}
For $s\in\R$ and $b\in\C^d$ choose $y=Eb-s\Xi v$. Expanding
$(z_i-M_i^{-1}y)^*M_i(z_i-M_i^{-1}y)\ge0$ and then using
\eqref{Ui} yields
\begin{align*}
 z_i^*M_i z_i+2s\Re(z^*\Xi v)
 &\ge 2\Re(b^*u)-
  \begin{pmatrix}b\\-sv\end{pmatrix}^{\!*}
             U_i\begin{pmatrix}b\\-sv\end{pmatrix}\\
 &=2\Re b^*(u+sB_i v)-b^*A_ib-s^2v^*D_i v .
\end{align*}
Take $b=A_i^{-1}(u+sB_i v)$, which maximizes the last expression
and gives $u^*L_i(s)u$. Use $s=\tau$ at endpoint zero and
$s=\tau-1$ at endpoint one. On adding with weights $1-\tau,\tau$
the two shift terms cancel by
$(1-\tau)\tau+\tau(\tau-1)=0$.
The fields at the endpoints are the same test variables evaluated
with different coefficients. In particular
$(1-\tau)D_{\rm b,0}+\tau D_{\rm b,1}=D_{\rm b}$. Apply \eqref{Mi}.
\end{proof}

\subsection{All changes of the density}
Write $D/(4\kappa^2)=D_{\rm b}+\Phi$. The term $\Phi$ is the sum of
$GJ$, the two terms in \eqref{extra}, and the following three lists.
In the first list sum the mixed changes over $I'\cup\{*\}$ and
the diagonal changes over $I'$. In the second and third lists
use $I\cup\{*\}$ and $I'$, respectively.
\begin{align}
 &(\Delta h_j+r\Delta h_j')[P_1,Q_j]
    +\ell_j\Delta h_j[P_j,Q_1]+\delta_j[P_j,Q_j],
                                                     \label{deltat}\\
 &g_j[P_3,Q_j]+\big(rg'_j(X-1/9)-g_j/9\big)[P_1,Q_j]
                                                       \notag\\
 &\qquad+\ell_jg_j(X-1/9)[P_j,Q_1]+3g_jY[Q_1,Q_j],\label{gterms}\\
 &-k_j[P_j,Q_3]+3Xk_j[P_j,Q_1]+rYk'_j[P_1,P_j]
                         +jYk_j[Q_1,Q_j].             \label{kterms}
\end{align}
For \eqref{gterms} use
$\dd(g_j(x_3-r/9))=g_j(P_3+3YQ_1-P_1/9)+
rg_j'(X-1/9)P_1$ and add the derivative of $Q_j$.
For \eqref{kterms} use
$\dd(k_jy_3)=k_j(Q_3-3XQ_1)+rYk_j'P_1$ and add the derivative
of $P_j$. These computations also show that the displayed three
lists are affine in $\tau$ for fixed $X,Y$.

The input \fn{tuned.json} specifies, in units $1/B$ with
$B=2^{50}$, the eight $\delta_j$ for $j=3,\ldots,17$ odd, and
the 27 entries at each knot in the order
\[
 (\Delta h_3,\ldots,\Delta h_{17},\Delta c),\qquad
 (g_1,\ldots,g_{17},g_*),\qquad(k_3,\ldots,k_{17}),
\]
where all ordinary indices are odd and $\Delta c=\Delta h_*$.
The first three knot records are zero.

Let $H_\Phi$ be the Hermitian matrix on $u$ with
$u^*H_\Phi u=-2\Phi$, formed as follows. Write $p_j=P_j$ and
$q_j=-\ii Q_j$ for the slots. A summand $a[P_i,Q_j]$ gives the
entry $-a$ at $(p_i,q_j)$ and its transpose. A summand $a[P_i,P_j]$
or $a[Q_i,Q_j]$ gives $\ii a$ at the corresponding pair of slots
and the conjugate entry in reverse order. These rules follow from
$2\Re(\ii a\bar x y)=-2a\Im(\bar x y)$ and
$\overline{q_i}q_j=\overline{Q_i}Q_j$.

\begin{proposition}[Sufficient matrix test]\label{densitytest}
Suppose both endpoint inequalities \eqref{projection} and
\eqref{Ui} hold with $M_i>0$ on each interval. If
\begin{equation}\label{required}
                      L(\tau)+H_\Phi\succeq0
\end{equation}
for every radial parameter and allowed position, then the action
\eqref{actionformula} is a lower bound on the area of every filling.
\end{proposition}
\begin{proof}
By \eqref{required} and Lemma~\ref{coupling},
\[
       2\Phi\le u^*L(\tau)u\le 1/(2\kappa^2)-2D_{\rm b} .
\]
Consequently $4\kappa^2(D_{\rm b}+\Phi)\le1$, including one-sided
limits. This is precisely the hypothesis of Lemma~\ref{action}.
\end{proof}

\section{The angular inequalities in integer arithmetic}\label{angular}
We construct the matrices of Lemma~\ref{bessel} and verify both
endpoint inequalities with rational arithmetic. The auxiliary letters
\(A,E,U,G,X,Y,p\) within the next two lemmas refer only to scalar
polynomials or functions of the angle. In this calculation the pole
mass is denoted by \(\pi_0\).
Write \(\mathrm c_j=\cos(ju)\), \(\mathrm s_j=\sin(ju)\). Put \(j_a=2a+1\) for \(0\le a<L\) and \(\xi=e^{2\ii u}\). A real symmetric Laurent polynomial \(A(\xi)=\sum_ka_{|k|}\xi^k\) is an even \(\pi\)-periodic function of \(u\) with \(\av{A\cos2ku}=a_k\). We consider weights
\begin{equation}\label{eq:corner}
              V(u)=A(u)+|\sin u|\,E(u)
\end{equation}
with two such polynomials. They are continuous, even and \(\pi\)-periodic. Put
\begin{equation}\label{eq:tau}
     \zeta(q)=\frac{1}{1-4q^2}\quad(q\in\mathbb Z),\qquad\text{so that}\qquad
     \av{|\sin u|\cos2qu}=\frac2\pi\zeta(q).
\end{equation}

\begin{lemma}\label{lem:moments}
For \(V\) as in \eqref{eq:corner} let \(V_k=\av{V\cos2ku}\). Then
\begin{align}
 V_k&=a_k+\frac2\pi\sum_{m\in\mathbb Z}e_{|m|}\zeta(k-m),\label{eq:Vk}\\
 2\av{V\mathrm c_{j_a}\mathrm c_{j_b}}&=V_{|a-b|}+V_{a+b+1},\qquad
 2\av{V\mathrm s_{j_a}\mathrm s_{j_b}}=V_{|a-b|}-V_{a+b+1},\label{eq:coeff}\\
 2\av{V\mathrm s_{j_a}\sigma}&=\frac{a_0}{j_a}+2j_a\sum_{k\ge1}\frac{a_k}{j_a^2-4k^2}
            +\frac\pi4\bigl(e_a-e_{a+1}\bigr),\label{eq:cross}\\
 2\av{V\sigma^2}&=\frac{\pi^2}{8}a_0+\frac\pi4\sum_{m\in\mathbb Z}e_{|m|}\zeta(m).\label{eq:sqsq}
\end{align}
\end{lemma}
\begin{proof}
The integral \(\frac1\pi\int_0^\pi\sin u\cos2qu\di u\) gives \eqref{eq:tau}, and \eqref{eq:Vk} follows by expanding \(E\cos2ku\). The product-to-sum formulas give \eqref{eq:coeff}. For \eqref{eq:cross}, \(2\av{A\mathrm s_j\sigma}=\frac12\int_0^\pi A(u)\sin(ju)\di u\) and \(\int_0^\pi\sin(ju)\cos(2ku)\di u=2j/(j^2-4k^2)\) for odd \(j\). Moreover \(|\sin u|\sigma(u)=(\pi/4)\sin u\) and \(2\sin u\sin(j_au)=\cos2au-\cos2(a+1)u\). Finally \(\sigma^2=\pi^2/16\) and \(\av{V}=V_0\).
\end{proof}

Let \(s^2\) denote the polynomial \((2-\xi-\xi^{-1})/4=\sin^2u\). For a symmetric Laurent polynomial \(b\) write \([b]_0=b_0\), \(\norm{b}_{\ell^1}=\sum_k|b_k|\) and \(\zeta[b]=\sum_{m\in\mathbb Z}b_{|m|}\zeta(m)\), so that \(\av{b}=[b]_0\) and \(\av{|\sin u|b}=(2/\pi)\zeta[b]\).

\begin{lemma}\label{lem:weight}
Let \(V=A+|\sin u|E\) and \(p=U+|\sin u|G\) with real symmetric Laurent polynomials \(A,E,U,G\). Put
\[
    X=AU+s^2EG,\qquad Y=AG+EU,\qquad \epsilon=\norm{1-X}_{\ell^1}+\norm{Y}_{\ell^1}.
\]
If \(\epsilon<1\), \(V(\pi/2)>0\) and
\begin{equation}\label{eq:weight}
   \bigl[2U-UX-s^2GY\bigr]_0+\frac2\pi\,\zeta\bigl[2G-UY-GX\bigr]+\epsilon^2\le1,
\end{equation}
then \(V>0\) everywhere and \(\av{1/V}\le1\).
\end{lemma}
\begin{proof}
We have \(Vp=X+|\sin u|Y\), hence \(|1-Vp|\le\epsilon<1\) at every \(u\). Thus the continuous function \(V\) has no zero, and it is positive at \(\pi/2\). The identity
\[
               \frac1V=p(2-Vp)+\frac{(1-Vp)^2}{V}
\]
gives \((1-\epsilon^2)\av{1/V}\le\av{p(2-Vp)}\). Expanding \(p(2-Vp)=(U+|\sin u|G)(2-X-|\sin u|Y)\) shows that the mean on the right is the sum of the first two terms of \eqref{eq:weight}.
\end{proof}

\subsection{Data and reciprocal bound}
Table~\ref{tab:data} describes the base data. The four polynomial
columns of \fn{pole160.json} are stored separately as described in
Appendix~\ref{app:data}.
Here \(B=2^{50}, L=160, n=144\). The letter $L$ without argument denotes the number of frequencies. The two endpoints at interval \(k\)
are at array positions \(i=2k+\varsigma\) for \(\varsigma=0,1\),
with knot index \(z=k+\varsigma\). Coefficients at the knots
are interpolated affinely, as is \(f\) from its two one-sided values.
The constants \(t_j^0\) are unchanged between intervals.
\begin{table}[ht]
\centering\small
\caption{Data in the certificate. All array indices start at zero.}\label{tab:data}
\begin{tabular}{@{}ll@{}}
\toprule
Key & Meaning\\
\midrule
\fn{B} & common denominator \(B\)\\
\fn{r} & \(R_k=Br_k\), with \(0=R_0<\cdots<R_n=B\)\\
\fn{h} & \(H_{k,a-1}=Bh^0_{j_a}(r_k)\) for \(1\le a<L\)\\
\fn{c} & \(\chi_k=Bc^0(r_k)\), with \(\chi_0=\chi_1=0\) and \(\chi_n\ge0\)\\
\fn{ts} & \(\tau_a=Bt^0_{j_a}\) for \(a>0\), with \(\tau_0=0\)\\
\fn{f} & \(\varphi_i=B\) times the one-sided value of \(f\) at position \(i\)\\
\fn{poly} & four lists \(BA,\ BE,\ BU,\ BG\) of coefficients at position \(i\)\\
\fn{pole} & \(\Pi_i=B\pi_0\) at position \(i\), with \(0\le\Pi_i<B\)\\
\bottomrule
\end{tabular}
\end{table}

At endpoint record $i$ use $\pi_0=\Pi_i/B$ for the point mass
called $p$ in \eqref{doubled}, and $w=V/(1-\pi_0)$ for the angular
weight. With the auxiliary polynomial $p=U+|\sin u|G$ from
Lemma~\ref{lem:weight}, the tests below imply
\[
        \av{1/w}+\pi_0=(1-\pi_0)\av{1/V}+\pi_0\le1 .
\]
Here are the integer operations for the reciprocal estimate.
Use bold letters $\mathbf A,\mathbf E,\mathbf U,\mathbf G$ for
the four one-sided coefficient lists scaled by $B$. A list
$(b_0,\ldots,b_m)$ represents $b_0+\sum_{k=1}^m b_k(\xi^k+\xi^{-k})$.
Append zeros as necessary. Ordinary multiplication means convolution
of the two-sided lists and restriction to nonnegative indices.
Write $\mathcal S b$ for multiplication by $4s^2=2-\xi-\xi^{-1}$.
Its entries are $2b_0-2b_1$ and $2b_k-b_{k-1}-b_{k+1}$ for $k>0$.
Compute
\[
 \mathbf X=4\mathbf A\mathbf U+\mathcal S(\mathbf E\mathbf G),
 \qquad\mathbf Y=4(\mathbf A\mathbf G+\mathbf E\mathbf U).
\]
These are $4B^2$ times $X,Y$ in Lemma~\ref{lem:weight}.
Use the two-sided $\ell^1$ norm, counting nonconstant coefficients
twice, to check
\[
  \varepsilon_B=\norm{4B^2-\mathbf X}_{\ell^1}
                  +\norm{\mathbf Y}_{\ell^1}<4B^2 .
\]
The sign test is evaluation of $\mathbf A+\mathbf E$ at $\xi=-1$,
since $|\sin(\pi/2)|=1$.

Let $Q=2^{64}$ for this paragraph and define
\[
 \zeta^+(b)=b_0-\frac1Q\sum_{k\ge1}
          \left\lfloor\frac{2Qb_k}{4k^2-1}\right\rfloor,\qquad
 \zeta^-(b)=-\zeta^+(-b).
\]
Then $\zeta^-(b)\le\zeta[b]\le\zeta^+(b)$ even for signed
coefficients. Set
\begin{align*}
 \Theta_1&=32B^2\mathbf U_0-4[\mathbf U\mathbf X]_0
                    -[\mathcal S(\mathbf G\mathbf Y)]_0,\\
 \Theta_2&=32B^2\zeta^+(\mathbf G)
            -4\zeta^-(\mathbf U\mathbf Y+\mathbf G\mathbf X).
\end{align*}
Substituting the scaled polynomials shows that $\Theta_1$ equals
$16B^3[2U-UX-s^2GY]_0$, while $\Theta_2$ bounds
$16B^3\zeta[2G-UY-GX]$ from above. Since
$\varepsilon_B=4B^2\epsilon$, a sufficient test for
\eqref{eq:weight} is
\begin{equation}\label{eq:intweight}
             \Theta_1+\frac2\pi\Theta_2
                   \le16B^3-\frac{\varepsilon_B^2}{B}.
\end{equation}
Use the rational enclosure $\pi_-<\pi<\pi_+$ in
Section~\ref{sec:proof}, with denominator $\pi_-$ if
$\Theta_2\ge0$ and $\pi_+$ otherwise.

\subsection{Upper bounds for the two matrices}
Write $\pi_m=(\pi_-+\pi_+)/2$ and $\Pi=\Pi_i$ at the given
endpoint. We construct integer matrices with
\begin{equation}\label{eq:upper}
       C^+\succeq(B-\Pi)\widehat C,\qquad
       S^+\succeq(B-\Pi)\widehat S .
\end{equation}
The factor $(B-\Pi)$ cancels the denominator $1-\pi_0$ in the
angular weight and leaves $BV$. Write $\mathrm{rnd}$ for nearest
integer with ties to even and $\lfloor x\rfloor_b$ for
$2^{-b}\lfloor 2^b x\rfloor$.

\smallskip\noindent\emph{Ordinary entries.}
For $0\le k<2L$ compute
\[
 m_k=\mathbf A_k+\mathrm{rnd}\left(
     \frac2{\pi_m}\sum_{j\in\mathbb Z}
       \mathbf E_{|j|}\lfloor\zeta(k-j)\rfloor_{160}\right).
\]
The two input lists $\mathbf A,\mathbf E$ have length below $2^{20}$
and $\sum_{j\ge0}|\mathbf E_j|<2^{70}$. These are checked
inequalities. Since $|\zeta|\le1$, $\pi_->3$ and
$\pi_+-\pi_-<6\cdot10^{-27}$, we have
$|2/\pi_m-2/\pi|<10^{-27}$. The two errors inside rounding
contribute at most $2^{71}(2^{-160}+10^{-27})<10^{-5}$.
Thus $|m_k-BV_k|<1$. Before diagonal corrections the ordinary blocks
have entries $m_{|a-b|}+m_{a+b+1}$ and $m_{|a-b|}-m_{a+b+1}$.
The error in each is less than two by \eqref{eq:coeff}.

\smallskip\noindent\emph{The extra sine row.}
For $j=2a+1$ compute
\[
 x_j=\left\lfloor\mathbf A_0/j\right\rfloor_{64}+
       \sum_{k\ge1}\left\lfloor
          \frac{2j\mathbf A_k}{j^2-4k^2}\right\rfloor_{64}.
\]
The mixed entry with $\sigma$ is
$\lfloor x_j+1/2\rfloor+
\mathrm{rnd}((\mathbf E_a-\mathbf E_{a+1})\pi_m/4)$.
The first error is at most $1/2+2^{20-64}<1$. The second is
at most $1/2+2^{70}(\pi_+-\pi_-)/8<1$.
For the last diagonal put
$\mathcal P(x)=\pi_+x$ if $x\ge0$ and $\pi_-x$ otherwise.
This increasing function bounds multiplication by $\pi$ from above.
The initial diagonal is
\[
  1+\left\lfloor
     \mathcal P(\mathcal P(\mathbf A_0/8))
                     +\mathcal P(\zeta^+(\mathbf E)/4)
                 \right\rfloor .
\]
It is an upper bound by \eqref{eq:sqsq}. The argument of the floor
is positive because it bounds the strictly positive squared norm,
so truncation toward zero gives the same integer.

\smallskip\noindent\emph{The extra cosine row and diagonal corrections.}
At $\Pi>0$ use the isolated entry
$\lfloor B(B-\Pi)/(2\Pi)\rfloor+1$ in $C^+$.
At $\Pi=0$ take the dummy entry of $\widehat C$ to be $1/B$,
put $1$ in $C^+$, and check $c^0(r_z)=0$ and the vanishing of
the shift row at $P_*$. In these data $\Pi_i=0$ exactly for
$i=0,1,2$.

Add $2L$ on the ordinary cosine diagonal, $2L+2$ on the ordinary
sine diagonal and $2L$ on the last sine diagonal. In the difference
from the desired matrix the excess in each ordinary cosine row
exceeds $2L-2$, covering $L-1$ errors of size less than two.
The ordinary sine rows have excess greater than $2L$, covering $L$
such errors. The final sine row has excess at least $2L$. The
isolated cosine entry is already an upper bound. These differences
are positive semidefinite because
$2|x_i x_j|\le |x_i|^2+|x_j|^2$ and the diagonal in each row
dominates the sum of the absolute off-diagonal entries.
This proves \eqref{eq:upper}.

For the products of integer arrays \(a,b\) in these operations
one may use ordinary convolution. The implementation packs them into
integers in base \(256^m\), choosing \(256^m>2H\), where
\(H=\#a\max(1,\|a\|_\infty)\max(1,\|b\|_\infty)\).
Each signed product coefficient is in \([-H,H]\). Adding the integer
with every digit \(H\) to the product therefore permits exact digit
extraction without carries or borrows.

In the convolution for $m_k$, if the maximum nonnegative
index of $\mathbf E$ is $b$, the two-sided list starts at $-b$.
The table of floors for $\zeta$ starts at $-b$ and ends at
$2L+b-1$. Thus the desired output for frequency $k$ is at zero-based
index $k+2b$.

\subsection{The matrix test and the two elimination directions}
To distinguish an endpoint record from its side,
$i=2k+\varsigma$ labels the record below. In formulas involving
$M_i,U_i,A_i,B_i,D_i$ the subscript refers to its side $\varsigma$
on the fixed interval, as in Section~\ref{verify}.

Write \(\Delta=R_{k+1}-R_k\). The integer matrix \(\widehat V\) of order \(L+1\) below is \(L\Delta B\) times \(T\) at position \(i\). Its nonzero entries are, for \(0<a<L\),
\begin{equation}\label{eq:matrixdata}
 \begin{aligned}
 \widehat V_{00}&=L\Delta\varphi_i, &\widehat V_{aa}&=L\Delta\tau_a,\\
 \widehat V_{0a}&=L\bigl(\Delta H_{z,a-1}+R_z(H_{k+1,a-1}-H_{k,a-1})\bigr),
     &\widehat V_{a0}&=L\Delta j_aH_{z,a-1},\\
 \widehat V_{0L}&=L\bigl(\Delta\chi_z+R_z(\chi_{k+1}-\chi_k)\bigr),&\widehat V_{L0}&=L\Delta\chi_z .
 \end{aligned}
\end{equation}
The entries in the first row use the slopes of the piecewise affine functions on the \(k\)-th interval. The matrix checked is
\begin{equation}\label{eq:integerK}
 \begin{pmatrix}
    L\Delta B(B-\Pi)\,C^+&C^+\widehat VS^+\\
    S^+\widehat V^{\tr}C^+&L\Delta B(B-\Pi)\,S^+
 \end{pmatrix}.
\end{equation}
Set \(C=C^+/(B-\Pi)\), \(S_1=S^+/(B-\Pi)\) and
\(D_0=\mathrm{diag}(C,-S_1)\). The matrix \eqref{eq:integerK} equals
\(\mathcal W D_0 M_i D_0\), with \(\mathcal W=L\Delta B(B-\Pi)^2\).
The shift data in \fn{shifts.json} are \(B\Xi\), one integer
matrix of size \(322\times 2\) per interval. Border the matrix by
columns \(\mathcal W D_0[E,\Xi]\), their transposes and a lower
right block of zeros. At first take \(E\) to include both star
coordinates on every interval. After elimination an upper bound
can be restricted to the smaller principal submatrix when needed.

To verify the scaling, the ordinary columns of the border
are the corresponding columns of
$L\Delta B(B-\Pi)\,\mathrm{diag}(C^+,-S^+)$.
For a shift column multiply this matrix by the stored column $B\Xi$
and divide by $B$. All entries are integers. In the upper left
block of the congruence the two factors $C$ cancel the inverse
$C^{-1}$ down to $C$. In the mixed block the minus sign in $D_0$
cancels the minus sign of $-T$, leaving
$\mathcal W CT S_1=C^+\widehat V S^+$. The lower diagonal block
is obtained in exactly the same way as the upper one.

\begin{lemma}\label{schur}
Suppose a symmetric integer matrix has order at most \(m\).
At a positive leading pivot \(d\) with column below the pivot \(x\),
subtract \(\lfloor x_i x_j/d\rfloor\) from each entry of the trailing
block. Subtracting \(mI\) in addition gives a lower bound on the
Schur complement. Adding \(mI\) instead gives an upper bound.
\end{lemma}
\begin{proof}
For a block matrix with top row $(d,x^{\tr})$ and trailing block
$Y$, the Schur complement is $Y-xx^{\tr}/d$. Its quadratic form
at $u$ is the minimum of the original form on $(t,u)$ over complex
$t$, attained at $t=-x^{\tr}u/d$. Thus passing to this complement
preserves matrix inequalities when the pivots are positive. Using
integer floors in the subtraction changes each entry by less than
one. The norm of the symmetric error is at most its maximum absolute
row sum, at most $m$. This proves both assertions. The same reasoning
gives a lower bound when flooring the entries of an entire scaled
matrix and subtracting $mI$.

Inductively, for lower rounding each next exact pivot is at least
the computed pivot. If all computed pivots in a leading block are
positive, the corresponding exact block is positive definite by
successive square completion. For upper rounding, preexisting positive
definiteness of the exact leading block gives positive pivots at each
step. The trailing block need never be assumed positive.
\end{proof}

For the first pass the border has $20+2$ columns, so the full
order is $344$. Use the lower rule with $m=344$ at each of the
$322$ pivots in the order $P_1,\ldots,P_{319},P_*$ followed by
the corresponding sine slots, taking odd indices. All pivots
are checked to be positive. Since $C,S_1$ are positive definite,
the congruence in \eqref{eq:integerK} proves $M_i>0$. Writing
$F=[E,\Xi]$, the exact trailing Schur complement is
\[
 -(\mathcal W D_0F)^{\tr}(\mathcal W D_0M_iD_0)^{-1}
              (\mathcal W D_0F)=-\mathcal W F^{\tr}M_i^{-1}F .
\]
Negation of the computed lower bound and division by $\mathcal W$
give \eqref{Ui}. Where the two star slots are omitted, take the
indicated principal submatrix at this point. This last restriction
preserves the upper bound. There are two tests at each of the 144
initial intervals, including separate one-sided tests at shared knots.

\section{Cubic coefficients and positions}\label{cubic}
\subsection{The second elimination}
One must now obtain a lower bound on \eqref{Li} from the upper
bound \eqref{Ui}. Set $S=10^{28}$. At an endpoint form the
integer matrix
\[
  \mathcal W\begin{pmatrix}
    A_i&I_d&B_i\\
    I_d&0&0\\
    B_i^{\tr}&0&D_i
  \end{pmatrix}.
\]
Here $d=18$ or $20$, and $\mathcal W$ is the same positive integer
as in the first pass. The negative Schur complement after elimination
of the leading $d$ coordinates, divided by $\mathcal W$, is
\[
   H_i=\begin{pmatrix}
      A_i^{-1}&A_i^{-1}B_i\\
      B_i^{\tr}A_i^{-1}&B_i^{\tr}A_i^{-1}B_i-D_i
   \end{pmatrix}.
\]
Its restriction to $(u,sRu)$ gives \eqref{Li}. Since $A_i>0$,
we may apply the upper rule of Lemma~\ref{schur} with $m=2d+2$
at every pivot. Denote the resulting integer trailing block by $Y$.
Then
\[
       \underline H_i =
       \frac{\lfloor -SY/\mathcal W\rfloor-(d+2)I_{d+2}}{S}
                            \preceq H_i ,
\]
where floors act entrywise. Restriction preserves this inequality.
If $\underline H_i$ has blocks $U,V,V^{\tr},W$ in row order,
its restricted matrix is
$U+s(VR+R^{\tr}V^{\tr})+s^2R^{\tr}WR$.
This proves a lower quadratic matrix bound for every $s$,
including the negative values used at the right endpoint.

\subsection{The radial cubic}

For the two lower quadratics just computed write
$A+Bs+Cs^2$ and $D+Es+Fs^2$ in temporary matrix notation.
In \eqref{Lcubic} weight them by $1-\tau,\tau$ at $s=\tau,\tau-1$.
These weights are nonnegative. The result is a lower bound on
$L(\tau)$. Its four Bernstein coefficients for the basis
$\binom3j\tau^j(1-\tau)^{3-j}$ are
\begin{equation}\label{bern}
 A,\qquad (2A+D+B-E+F)/3,\qquad
 (A+2D+B+C-E)/3,\qquad D .
\end{equation}
Indeed the endpoint values are $A,D$, and the endpoint derivatives
are $D-A+B-E+F$ and $D-A-B-C+E$. For a cubic in this basis the
derivatives are three times the first and last successive differences
of coefficients, which gives \eqref{bern}.

\subsection{A real matrix for the position dependence}
Reorder $u=(u_{\rm rest},v)$ with $v=(p_1,q_1)$ last. The other
slots have the order $p_3,\ldots,p_{17},p_*$ followed by
$q_3,\ldots,q_{17},q_*$, with odd indices and with the stars
omitted on the first two intervals. Introduce the column
\begin{equation}\label{lift}
     (u_{\rm rest},v,Xv,\ii Yv).
\end{equation}
Call the last four slots $\tilde p_1,\tilde q_1,\hat p_1,\hat q_1$
respectively. A matrix on these slots is tested only on columns
of the form \eqref{lift}. This allows the use of a real symmetric
matrix even for terms involving imaginary entries.

First include the affine changes \eqref{deltat}--\eqref{kterms}.
In \eqref{bern}, embed all six matrices in the larger space by the
permutation just described and zero extension. Replace $A,D$ by
their sums with the respective endpoint changes. The resulting
additions to the four coefficients are the left change, two thirds
of the left plus one third of the right, one third of the left
plus two thirds of the right, and the right change. These are exactly
the Bernstein coefficients of the affine interpolant.

Here is the full entry rule for each endpoint. Let $\dot a=ra'(r)$
be computed with the one-sided slope of the coefficient on that
interval. Every row of the table adds the last entry at the pair of
slots in the middle column and also at the reversed pair. Coincident
instructions are added, including those for $j=1$.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Range & Pair & Increment\\
\midrule
$j\in I'$ & $(p_j,q_j)$ & $-\delta_j$\\
$j\in I'\cup\{*\}$ & $(p_1,q_j)$ & $-\Delta h_j-\dot{\Delta h}_j$\\
 & $(p_j,q_1)$ & $-\ell_j\Delta h_j$\\
\midrule
$j\in I\cup\{*\}$ & $(p_3,q_j)$ & $-g_j$\\
 & $(q_j,p_1)$ & $(g_j+\dot g_j)/9$\\
 & $(p_j,q_1)$ & $\ell_jg_j/9$\\
 & $(q_j,\tilde p_1)$ & $-\dot g_j$\\
 & $(p_j,\tilde q_1)$ & $-\ell_jg_j$\\
$j\in I'\cup\{*\}$ & $(q_j,\hat q_1)$ & $-3g_j$\\
\midrule
$j\in I'$ & $(p_j,q_3)$ & $k_j$\\
 & $(p_j,\tilde q_1)$ & $-3k_j$\\
 & $(p_j,\hat p_1)$ & $-\dot k_j$\\
 & $(q_j,\hat q_1)$ & $-jk_j$\\
\bottomrule
\end{tabular}
\end{center}
For example
$2\Re(\bar q_j\hat q_1)=2Y[Q_1,Q_j]$.
The row $-3g_j$ therefore supplies minus twice
$3g_jY[Q_1,Q_j]$. For $j=1$ this determinant is zero, explaining
the omitted entry. Likewise $2\Re(\bar p_j\hat p_1)=2Y[P_1,P_j]$.
The ordinary and tilde pairs use
$\Re(\bar p_i q_j)=[P_i,Q_j]$ and
$\Re(\bar p_i\tilde q_1)=X[P_i,Q_1]$.
These identities verify the table against the three density lists.
On the first two intervals only the first row is needed.

For each changed endpoint matrix $M$ on the $d+4$ slots use
$\lfloor SM\rfloor-(d+4)I$ as a lower bound at integer scale
$S$. The other four matrices in \eqref{bern} already have this
scale and are unchanged. The endpoint roundings enter the four
Bernstein matrices only with nonnegative coefficients. Multiplication
by $3S$ thus gives four integer matrices, each bounding the
corresponding coefficient from below relative to the quadratics
constructed in the second elimination. The position is immaterial
on the first two intervals, where we use $X=Y=0$.

\subsection{Subdivision and the two level constraints}
Divide $[r_k,r_{k+1}]$ into $q$ equal subintervals, with $q=2$
or $32$ respectively for the two rows of Table~\ref{tab:main}.
For a subinterval with index $l\in\{0,\ldots,q-1\}$, use its own
affine parameter $\xi$ so that $\tau=(l+\xi)/q$.
A cubic Bernstein expansion with coefficients $C_0,\ldots,C_3$
is the diagonal of the symmetric multi-affine function
\[
 B(x_1,x_2,x_3)=\sum_{J\subset\{1,2,3\}} C_{|J|}
                       \prod_{a\in J}x_a\prod_{b\notin J}(1-x_b).
\]
Indeed terms with the same size of $J$ coincide on the diagonal.
Writing $\tau=(1-\xi)l/q+\xi(l+1)/q$ in each argument shows
that the $j$th new coefficient is $B$ evaluated at $3-j$ copies
of $l/q$ and $j$ copies of $(l+1)/q$. In particular the integer
weights for the initial four matrices are the coefficients, in
increasing powers of $t$, of
\begin{equation}\label{split}
                (q-l+lt)^{3-j}(q-l-1+(l+1)t)^j .
\end{equation}
They are nonnegative and sum to $q^3$. They preserve the lower bounds
and change the scale from $3S$ to $D_q=3q^3 S$.

Use the pair $\lambda_j,\mu_j$ recorded on this subinterval at scale
$D_q$ in \fn{frozen.json} or \fn{harmonic.json}. Here and in
$G_j$, $j=0,\ldots,3$ is the Bernstein index. The functions are
obtained by summing these coefficients against
$\binom3j\xi^j(1-\xi)^{3-j}$. At each index add the following
entries and their transposes, multiplying by $D_q$ in the integer
matrix.
\begin{center}
\begin{tabular}{@{}lrlr@{}}
\toprule
Pair & Increment & Pair & Increment\\
\midrule
$(q_3,p_1)$ & $\lambda_j$ & $(q_1,\tilde p_1)$ & $-3\lambda_j$\\
$(q_3,\tilde p_1)$ & $\mu_j$ & $(p_3,\hat p_1)$ & $\mu_j$\\
$(\tilde p_1,\tilde q_1)$ & $-3\mu_j$ &
$(\hat p_1,\hat q_1)$ & $3\mu_j$\\
\bottomrule
\end{tabular}
\end{center}
Indeed the two entries on the first row give
$2\lambda_j J_{13}-6\lambda_j XJ$. Those on the second row
give $2\mu_j XJ_{13}+2\mu_j YK$. The last row gives
$-6\mu_j(X^2-Y^2)J$. Hence together they give exactly minus twice
\eqref{extra} at this Bernstein index. All these additions vanish
when $k<2$.

\subsection{Eliminating the other slots and checking a polygon}
For each fixed radial coefficient the real matrix has size $d+4$.
Partition it into the first $d-2$ and the last six coordinates.
Eliminate the first $d-2$ with lower rounding, subtracting $(d+4)I$
at every step. All these pivots are tested to be positive. Let $H$
be the remaining lower matrix of order six at integer scale.
Lemma~\ref{schur} implies that the original quadratic form is at
least the quadratic form of $H$ on the final six coordinates,
because the exact Schur complement is the minimum over the other
coordinates. The as yet unspecified $G$ only changes the $(p_1,q_1)$
entry and its transpose. Hence it can be included after elimination
with exactly the same effect. The restriction of $H$ to
$(v,Xv,\ii Yv)$ is the two by two matrix
\[
     R_Z^* H R_Z,\qquad R_Z=\begin{pmatrix}I_2\\XI_2\\\ii YI_2\end{pmatrix},
\]
where $R_Z$ denotes the vertical stack of the three indicated blocks.
Explicit entries appear in Appendix~\ref{app:replay}.

For a position-dependent interval choose the disk of \eqref{disk}
with center $a^2/9$ and radius $(1-a^2)/(3a)$. For the first
row of Table~\ref{tab:main} use the left endpoint $a$ of the
initial interval and $N=64$. For the second use the left endpoint
of the subinterval and $N=60$. These endpoints are positive.
Circumscribe a polygon using tangent lines with outward normals
\[
 n_h=\frac{(N^2-h^2,2Nh)}{N^2+h^2},\qquad 0\le h\le N,
\]
and their reflections in both axes. The normals are unit vectors
in angular order in the first quadrant, including its two endpoints.
The intersection of the inward half planes contains the disk.
There are $4N$ distinct supporting lines. Consecutive normals have
angular separation less than $\pi$, so the polygon is bounded.
To construct its vertices for $0\le h<N$, the intersection of
the two consecutive tangents on the unit circle has coordinates
\[
        \frac{(N^2-h(h+1),\ (2h+1)N)}{N^2+h(h+1)} .
\]
Taking its inner products with $n_h,n_{h+1}$ gives one in each case.
Reflect in the coordinate axes, multiply by the radius and translate
by the center. All the resulting points are rational.
At each vertex restrict by $R_Z$ as above.

For an edge with endpoints $Z_0,Z_1$ we need the middle quadratic
Bernstein matrix as well. Evaluate the restriction at the midpoint
and add to its real off-diagonal entry
\begin{equation}\label{adjust}
          \frac{3\mu}{4}\Re\big((Z_1-Z_0)^2\big).
\end{equation}
Indeed the middle coefficient of $\Re Z^2$ on the segment is
$\Re(Z_0 Z_1)$, and the entry for this term is $-3\mu\Re Z^2$.
This argument concerns the matrix \emph{before} elimination. At the
midpoint the rounded and restricted lower bound holds for that matrix,
and \eqref{adjust} acts only on the retained two slots. Adding it
therefore certifies a lower bound for the middle coefficient as well.
Algebraically, completing the square in the eliminated variables
gives a nonnegative square plus the exact Schur complement. Adding
a form on the retained slots changes only this last term. This is why
the same correction applies to the computed lower bound. No
harmonicity of the rounded Schur complement is needed.
All entries of $H$ are real. The substitution $Y\mapsto-Y$
conjugates the restricted matrix and leaves the correction unchanged,
so the lower half of the polygon is covered by reflection.

For each resulting matrix
$\left(\begin{smallmatrix}a'&b+\ii h\\b-\ii h&d\end{smallmatrix}\right)$
the scalar $G$ subtracts from $b$. The checker verifies $a',d>0$,
$a'd\ge h^2$, and finds a common grid point in the intervals
$[b-\sqrt{a'd-h^2},b+\sqrt{a'd-h^2}]$ using integer square roots.
This proves positivity first on every edge by the quadratic Bernstein
basis, then over the disk, and finally throughout the radial subinterval
by the cubic Bernstein basis.

\begin{lemma}\label{harmonic}
The edge tests imply the required inequality for all realizable
positions and all radial parameters.
\end{lemma}
\begin{proof}
Consider the exact matrix of one radial Bernstein coefficient on \(u\)
before the introduction of the redundant slots and before rounding
the lift. Its quadratic form at each fixed vector is the sum of an
affine function of \(X,Y\) and a multiple of \(X^2-Y^2\). In
particular it is harmonic. The preliminary bounds for \(L_i\) are
independent of position and cause no difficulty here. Rounding the
lift can introduce a multiple of \(|Z|^2\), so it is important to
apply the harmonic minimum principle to the stated exact matrix.

On each edge the values at the two ends and the corrected midpoint
are precisely the three Bernstein coefficients of that exact quadratic
on the edge. The bounds just computed certify them by restriction from
below, using the same correction \eqref{adjust} on both sides at the
midpoint. The three basis functions are nonnegative and sum to one,
so every quadratic form is nonnegative on the boundary. The minimum
principle gives the same conclusion inside. The polygon contains the
disk at its chosen left endpoint and Lemma~\ref{disklemma} therefore
covers the full subinterval. Summing with the nonnegative cubic basis
proves the claim. The position-independent case needs just the single
test at zero.
\end{proof}

\section{The verified integral}\label{sec:proof}
\subsection{The scalar interval and the common controls}
The preceding tests are finite. In each position test, write
$a',b,d,h$ for the entries after scaling by $D_q$ and before
subtracting the unknown integer $D_qG_j$ from $b$. Multiply all
four entries by $d_0^2$, where $d_0$ is a common denominator for the
position coordinates. At an edge midpoint use twice the product of
the vertex denominators. This also clears the denominator in
\eqref{adjust}. Call the resulting integers $A_0,B_0,C_0,H_0$,
in that order. Require $A_0,C_0>0$ and
$A_0C_0-H_0^2\ge0$. With
$w_0=\lfloor\sqrt{A_0C_0-H_0^2}\rfloor$, the determinant condition
on the candidate integer $t=D_q G_j$ is exactly
\[
      |B_0-d_0^2t|\le w_0
     \quad\Longleftrightarrow\quad
 \left\lceil\frac{B_0-w_0}{d_0^2}\right\rceil
 \le t\le \left\lfloor\frac{B_0+w_0}{d_0^2}\right\rfloor .
\]
The square root may be rounded down because the absolute value on
the left is integral. Form the maximum lower endpoint and the minimum
upper endpoint over all tests for this coefficient. Check the former
does not exceed the latter and take the latter as $t$. Each control
is chosen once for the entire polygon. These controls are recomputed,
then compared one by one with the supplied record.

\subsection{Exact integration and rational bounds}
For a cubic with Bernstein coefficients $G_0,\ldots,G_3$ on $[u,v]$,
\begin{equation}\label{integrate}
 \int_u^v rG(r)\di r=\frac{v-u}{20}
 \sum_{j=0}^3\big((4-j)u+(j+1)v\big)G_j .
\end{equation}
Indeed put $r=u+(v-u)\xi$. Integration by parts gives
$\int_0^1 \xi^a(1-\xi)^b\di\xi=a!b!/(a+b+1)!$ for nonnegative
integers $a,b$. Hence the integrals of the four cubic basis
functions equal $1/4$ and their first moments are $(j+1)/20$.
On an initial interval $[u,v]$ integrate the affine $f$ similarly,
obtaining
\[
          \int_u^v rf(r)\di r=
    \frac{v-u}{6}\big((2u+v)f(u)+(u+2v)f(v)\big)
\]
with the one-sided values from this interval. The boundary and
pole terms are
\[
 b_\partial=\sum_{\J'}\left(
       \frac{h_j^0(1)+\Delta h_j(1)}j+
       \frac{t_j^0+\delta_j}{2j^3}\right),\qquad
 c(1)=c^0(1)+\Delta c(1).
\]
Absent changes here are zero. Let
$a=\int_0^1 r(f+G)\di r+b_\partial$. Then $a,c(1)$ are rationals
and $A=32a/\pi+4\pi c(1)$.

For every use of $\pi$ in the proof put
\[
 l(d)=\sum_{j=0}^{17}\frac{(-1)^j}{(2j+1)d^{2j+1}},\qquad
 u(d)=l(d)+\frac{1}{37d^{37}},\qquad
 \begin{aligned}
 \pi_-&=16l(5)-4u(239),\\
 \pi_+&=16u(5)-4l(239).
 \end{aligned}
\]
The alternating series for $\arctan(1/d)$ gives strict lower and
upper bounds $l(d),u(d)$ for $d=5,239$. If
$\beta=\arctan(1/5)$, then
$\tan(2\beta)=5/12$ and $\tan(4\beta)=120/119$. Subtraction
of $\arctan(1/239)$ gives tangent one, and the resulting angle
lies in $(0,\pi/2)$ since $0<\arctan(1/239)<\beta<1/5$.
Thus $4\beta-\arctan(1/239)=\pi/4$, proving
\[
 3<\pi_-<\pi<\pi_+,\qquad
 \pi_+-\pi_-=\frac{16}{37\cdot5^{37}}+
                    \frac{4}{37\cdot239^{37}}<6\cdot10^{-27}.
\]
When bounding the action from below take $\pi_+$ in the denominator
if $a\ge0$ and $\pi_-$ otherwise. In the final term use $\pi_-$
since $c(1)\ge0$ is checked.

\begin{proof}[Proof of Theorem~\ref{main}]
The exact finite calculation is specified by the arrays of
Appendix~\ref{app:data} and the operations in
Sections~\ref{angular}--\ref{sec:proof}. The ancillary files contain
the full verification program. For each of the 288 endpoint
records the sign, reciprocal and pivot tests in Section~\ref{angular}
succeed. Thus the hypotheses of Lemma~\ref{bessel} and the upper
bounds \eqref{Ui} hold. The second elimination gives lower
quadratics and the radial and polygon tests succeed for every
Bernstein index. Lemma~\ref{harmonic} proves \eqref{required}.
Proposition~\ref{densitytest} now gives the same lower bound $A$
for every admissible surface.

The main verifier, \fn{check_harmonic.py}, reads the eleven JSON files in
the \fn{anc} directory. The optional positive integer argument sets
the number of worker processes for the 288 endpoint tests. The two integer outputs, in order, are
\[
 \begin{array}{lrr}
 \text{data}&\text{cubic controls}&\text{strict lower integer at }10^{-12}\\
 \hline
 \text{frozen}&1152&6224420804236\\
 \text{harmonic}&18432&6224440020976 .
 \end{array}
\]
The verifier subtracts one if the rational lower endpoint is an exact
multiple of the output unit. In particular the second form has one
fixed action strictly exceeding \(\bd\), common to all fillings. This
proves the strict inequality for the infimum.
\end{proof}

\section{What the holomorphic tests can detect}\label{dualSec}
We end with a criterion for deciding whether further holomorphic
tests can help at a fixed radius. Let \(D\subset\C\) be a closed disk
of positive radius and \(V\) a compact metric space of vectors, for example
the unit sphere in the retained coordinate space. Suppose
\(\Phi(z,v)\) is continuous and real, harmonic in \(z\), and
\(d(z,v)\) is continuous and holomorphic in \(z\) on the interior.
In our application \(\Phi\) is the unmodified quadratic test with
all other coefficients fixed and \(d\) is a constant multiple of
\(\mathfrak D\). We allow complex coefficients in this comparison.
\begin{proposition}\label{dual}
Put \(K_0=\partial D\times V\). Then
\[
 \sup_{f\in\C[z]}\min_{D\times V}\{\Phi+\Re(fd)\}
 =
 \min_{\nu}\int_{K_0}\Phi\di\nu ,
\]
where the right hand side ranges over probability measures on \(K_0\)
with \(\int z^k d(z,v)\di\nu=0\) for all \(k\ge0\). The minimum over
the empty set is \(+\infty\). For any such \(\nu\), the projection
of \(d\di\nu\) on the circle either vanishes or has support equal to
the entire circle.
\end{proposition}
\begin{proof}
By harmonicity we may minimize on \(K_0\). Integrating any test proves
one inequality. Fix a real \(t\) strictly below the right hand side.
By compactness of probability measures in the weak star topology,
some finite list of the moment conditions already excludes
\(\int\Phi\di\nu\le t\). Form the compact convex hull of the vectors
of those real and imaginary moments and \(\Phi\) evaluated at points
of \(K_0\). It misses the closed ray \(\{0\}\times(-\infty,t]\).
Strict separation gives a linear functional with nonnegative last
coefficient whose infimum on the hull exceeds its supremum on the ray.
If the last coefficient is zero, a sufficiently small positive one
preserves strict separation by compactness. Normalize it to one. The
other coefficients give a polynomial with \(\Phi+\Re(fd)>t\)
on \(K_0\). This proves equality, also for an infinite supremum.

The projected measure annihilates the holomorphic polynomials. Any
proper closed subset of a circle has connected complement and zero
planar measure. The Cauchy transform argument of
Proposition~\ref{mom} gives the dichotomy.
\end{proof}
For example, if a finite optimum is attained on both sides, a
minimizing probability is supported on points at which the maximizing
test attains its minimum. If these positions miss an open arc, the
weighted measure must cancel at each position in the sense of measures.
On the other hand, all the polynomial conditions permit a nonintegral
multiple of the measure from a single traversal of a circle. The
integer condition \eqref{wind} for a genuine level is extra information.
Whether it can be combined across levels to prove the conjectured
bound remains open.

\appendix
\section{A worked verification and a second integration}\label{app:replay}

\subsection{Electronic tables}\label{app:data}
The eleven JSON files in the \fn{anc} directory contain $1\,090\,502$
integers in total, counting the parameters and the two arrays of recorded
answers. The following specification fixes the interpretation of every
field. File names in the table omit the common ending \fn{.json}. In particular $B$,
$S$ and $D_q$ are scales for the represented numbers, never divisors
applied to indices or dimensions.
\begin{center}
\small
\begin{tabular}{@{}lrl@{}}
\toprule
File & Integer entries & Structure\\
\midrule
\fn{pole160} & 24082 & Seven numerical fields and four file names\\
\fn{poly_A} & 234463 & Lists for $BA$ at 288 endpoints\\
\fn{poly_E} & 254177 & Lists for $BE$ at 288 endpoints\\
\fn{poly_U} & 188681 & Lists for $BU$ at 288 endpoints\\
\fn{poly_G} & 233682 & Lists for $BG$ at 288 endpoints\\
\fn{shifts} & 92736 & $144\times322\times2$\\
\fn{tuned} & 3925 & $m,N$, knots and diagonal corrections\\
\fn{frozen} & 2306 & $q,N$ and a $288\times8$ table\\
\fn{harmonic} & 36866 & $q,N$ and a $4608\times8$ table\\
\fn{frozen_controls} & 1152 & $288\times4$\\
\fn{harmonic_controls} & 18432 & $4608\times4$\\
\bottomrule
\end{tabular}
\end{center}
\begin{enumerate}
\item In \fn{pole160} the arrays \fn{r}, \fn{c} have length $145$,
\fn{h} has $145$ rows of length $159$, and \fn{ts} has length $160$.
The arrays \fn{f} and \fn{pole} have length $288$. The field
\fn{poly} lists the four polynomial file names in the order
$A,E,U,G$. Each file is an array of $288$ variable-length lists of
integers. At index $i$, take list $i$ from each file in that order.
These four lists form record $i$ of the polynomial table in
Table~\ref{tab:data}. Each list begins with the constant coefficient.
Missing high coefficients are zero.
\item Divide \fn{shifts} record $k$ by $B$ for the matrix $\Xi$.
Its rows follow $z$ and its columns follow $v$ in
Section~\ref{verify}. In \fn{tuned} the field \fn{m} is $9$,
the number of ordinary indices retained in each half. Divide the
$145\times27$ array \fn{knots} and the eight entries \fn{dt}
by $B$ to obtain the changes listed in Section~\ref{verify}.
The field \fn{N} of \fn{tuned} is unused. The polygon is determined
by the next file.
\item In each of \fn{frozen} and \fn{harmonic} the two fields
\fn{q} and \fn{N} are the subdivision count and the number of
normals per quadrant excluding the final axis. The array
\fn{table} at row $kq+l$ is
$D_q(\lambda_0,\mu_0,\ldots,\lambda_3,\mu_3)$ on subinterval $l$
of initial interval $k$. The corresponding row in the controls
file is $D_q(G_0,G_1,G_2,G_3)$. These last arrays can be discarded
if the recomputed controls are used directly. The program compares
them to detect any change of arithmetic convention.
\end{enumerate}

\noindent For an integrity check, concatenate the eleven JSON files as
supplied, in increasing ASCII order of their file names, with no
separators. The SHA-256 digest of the resulting bytes, split over two
lines, is
\begin{center}
\ttfamily
33dda38f41723b18284dd3f6dbd8dacc\\
9002d82b903825941dad3f65cd2ceaa4
\end{center}
The digest identifies the input data. The mathematical checks use the
contents of the arrays.

The angular and endpoint calculations are in \fn{check_pole.py}.
The file \fn{compress.py} borders and eliminates the large matrices.
The estimate in \fn{check_joint.py} is an upper bound for the
\emph{negative} of a Schur complement. This accounts for the minus
sign in using its output for the final lower bound.
The file \fn{check_wide.py} constructs the four matrices for a full
interval, and \fn{check_harmonic.py} subdivides, restricts and integrates.
There are $144\cdot32=4608$ subintervals in the final test. In the
first $64$ the position is immaterial. Elsewhere the upper half of
the circumscribed polygon has $120$ vertices strictly above the axis,
$119$ intervening edges and two edges crossing the axis. Reflection
gives all the tests in the lower half. Thus the number of two by two
intervals for this row is
\[
                   4\bigl(64+4544\cdot241\bigr)=4380672 .
\]

\subsection{How to choose the two columns}
We explain the use of two columns by an exact calculation in the
case when the two endpoint matrices act on the same coordinates.
This also gives a way to design candidate coefficients. None of
the following choices has to be optimal for the proof.

Let $F=ER^{\tr}$, so $F^{\tr}z=v$. For this calculation alone
retain only $v$. Put $M=(M_0+M_1)/2$ and set
\[
       K=(F^{\tr}M^{-1}F)^{-1},\qquad
       Y=M^{-1}FK,\qquad \Xi=(M_1-M_0)Y .
\]
For prescribed $v$, the vector $Yv$ is the unique minimizer of
$z^*Mz$ under $F^{\tr}z=v$. Indeed $F^{\tr}Y=I$ and
$MY=FK$, so the mixed term in $z=Yv+w$ vanishes when
$F^{\tr}w=0$. In the two separate problems with the added term
$2s\Re z^*\Xi v$ the same vector is a minimizer at the midpoint,
because
\[
               M_iY+(1/2-i)\Xi=MY=FK,\qquad i=0,1.
\]
With equality in \eqref{Ui} for this two-coordinate selection,
the square completion in Lemma~\ref{coupling} is therefore exact
at $\tau=1/2$. The shifted problems have a common minimizer even
when the two unshifted endpoint problems do not. The calculation
motivates the columns. In the proof we retain more coordinates and
use the actual integer columns, including the zero row convention,
checking \eqref{Ui} separately.

There is also a simple reason for the last choice of scalar correction.
For fixed other data every factor of $G_j$ in \eqref{integrate}
is strictly positive on a subinterval of positive length in $[0,1]$.
Different controls do not interact in the sufficient Bernstein tests.
Hence taking the largest admissible integer in each computed
intersection maximizes the action within these tests on the chosen
grid. This statement imposes no optimality assumption on the shape
of the initial weights, the choice of mesh, or the other coefficients.

\subsection{One coefficient, from the subdivision to the final interval}
Take $k=2$, $l=0$, $j=0$, with zero-based indices. This is the first
position-dependent subinterval and its leftmost Bernstein coefficient.
The knots are $R_2=37165799033323$ and $R_3=55476314303028$.
The endpoints have common denominator $32B$ and numerators
$1189305569066336$ and $1207616084336041$. The subdivision
weights are $(32^3,0,0,0)$. At scale $D=3\cdot32^3\cdot10^{28}$
the first two integers of record $64$ are
\[
 D\lambda_0=8303273334580986601537536,\qquad
 D\mu_0=-36784792942496601604096 .
\]
Form the $24$ by $24$ matrix with these changes. Subtract the rounded
outer products and $24I$ at each of the first $18$ positive pivots
as in Lemma~\ref{schur}. Denote the remaining lower matrix by $H$,
indexed from $0$ through $5$, in the order $(v,Xv,\ii Yv)$.

Here are explicit restriction formulas. For $a,b\in\{0,1\}$ put
\[
 R_{ab}=H_{ab}+X(H_{a+2,b}+H_{a,b+2})+
       X^2 H_{a+2,b+2}+Y^2H_{a+4,b+4}.
\]
The diagonal entries are $R_{00},R_{11}$. The upper right entry before
subtracting the unknown integer $DG_0$ is $\beta+\ii h$, where
\begin{align*}
 \beta&=R_{01}+e,\\
 h&=Y\bigl(H_{05}-H_{41}+X(H_{25}-H_{43})\bigr).
\end{align*}
The number $e$ is zero at vertices and is \eqref{adjust} at scale $D$
at an edge midpoint. These formulas follow by multiplying by the
three block rows $I_2,XI_2,\ii YI_2$ and their conjugate transpose.
Here the blocks mixing the last pair with the other pairs have zero
symmetric contribution to the imaginary part on the diagonal.

For clarity, the intersection of two successive tangent lines with
unit normals $(a,b),(c,d)$ is the center plus the radius times
\[
                   \frac{(d-b,a-c)}{ad-bc}.
\]
Use the center and radius from \eqref{disk} at $R_2/B$ and take the
upper vertices in order from east to west. With
$w=R_{00}R_{11}-h^2$, the test at each position is
\[
 \lceil\beta-\sqrt w\rceil\ \le\ DG_0\ \le\
              \lfloor\beta+\sqrt w\rfloor.
\]
For $\beta=m/n$ with $n>0$ the upper endpoint is
$\lfloor(m+\lfloor\sqrt{\lfloor n^2w\rfloor}\rfloor)/n\rfloor$.
Negate the analogous expression with $-m$ for the lower endpoint.
Thus $w$ itself can be rational and the only square root operation
needed is the integer square root. Intersecting the $241$ intervals
gives
\begin{align*}
 -1960827516978375758350304592720123
       &\le DG_0,\\
 DG_0 &\le -8456728887647807462213407643.
\end{align*}
Vertex $41$ alone attains the upper endpoint. The latter integer is the
first entry of record $64$ in \fn{harmonic_controls}.

\subsection{Integrating without Bernstein moment formulas}
There is a short independent check of the integration and scaling.
On $[u,v]$ use the affine coordinate $\tau$ and evaluate $r f(r)$
at $\tau=0,1/2,1$ with weights $(1,4,1)/6$. For $rG(r)$ take
$\tau=h/4$, $0\le h\le4$, with weights $(7,32,12,32,7)/90$.
Multiply both sums by $v-u$, using the original intervals for the first
sum and the subintervals for the second. The rules integrate the
relevant polynomials exactly. This can be checked on $\tau^m$ for
$0\le m\le2$ and $0\le m\le4$, respectively, where the weighted sum
is $1/(m+1)$. To evaluate the cubic with integer controls, replace
adjacent entries $a,b$ by $(4-h)a+hb$ three times, then divide the
remaining number by $64D$. The binomial theorem gives precisely
the cubic at $h/4$.

Let $a$ denote the quantity in braces in \eqref{actionformula} and
let $b_\partial$ be the sum there. The following are lower endpoints
of rational enclosures of width $10^{-18}$ in the final calculation.
The displayed entries are rounded only for reporting.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Lower endpoint\\
\midrule
$\int_0^1 r f(r)\di r$ & $-0.124439555688903005$\\
$\int_0^1 rG(r)\di r$ & $-0.000611989400519351$\\
$b_\partial$ & $0.043943376693445153$\\
$c(1)$ including the correction & $0.561069003658279719$\\
$a$ & $-0.081108168395977201$\\
\bottomrule
\end{tabular}
\end{center}
In particular $a$ is negative. Both terms in $32a/\pi+4\pi c(1)$
increase with the variable replacing $\pi$. Substituting the lower and
upper Machin bounds into the \emph{exact} rational calculation yields
\[
          6.224440020976810198 < A < 6.224440020976810199.
\]
The upper endpoint bounds the action of this particular form. It gives
no upper bound on the area of a filling. The strict margin in
Theorem~\ref{main} exceeds $8.10\cdot10^{-13}$ for this certificate.

\subsection{Reproducing the certificate}
The six Python files and eleven JSON files in the ancillary directory
suffice for the finite calculation. Both checks use Python 3.10 or later
and only its standard library. Run the main verifier from that
directory. It recomputes every control before comparing the two arrays
with their recorded values, and checks the bounds in
Section~\ref{sec:proof}.

The separate program \fn{trace.py} takes the path to the ancillary
directory as its argument. It integrates both recorded actions by the
second quadrature rule. Its optional cell check also reproduces the
example above. For this calculation it uses the original endpoint
bounds and cubic construction, then forms the last Schur bound,
intersects the tangents and checks the two by two conditions
independently. The integration alone does not certify positivity.
The reduction from surfaces to the finite inequalities is the analytic
part of the proof.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}